\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{hchang}
\RequirePackage[dvipsnames,table]{xcolor}
\def\EMPH#1{\emph{\textcolor{BrickRed} {#1}}}
\def\textul#1{\ensuremath{\underline{\smash{\text{#1}}\vphantom{.}}}}
\usepackage{tikz}
\usepackage{thmtools}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\softO}{\widetilde O}
\hypersetup{pdftitle={Exact weighted planar diameter in almost-linear time},
  pdfauthor={}}

\begin{document}
\begingroup
\nolinenumbers
\thispagestyle{empty}
\advance\skip\footins by 1.25em\relax
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\begin{center}
{\LARGE\bfseries Exact weighted planar diameter\\[.18em]
in almost-linear time\footnote{\normalfont Curator: Hsien-Chih Chang,
\href{mailto:hsien-chih.chang@dartmouth.edu}{%
\texttt{hsien-chih.chang@dartmouth.edu}}}\par}
\end{center}
\vspace{1.4em}

\begin{abstract}
We give a Las Vegas algorithm that computes the exact diameter of an
$n$-vertex undirected planar graph with polynomially bounded
nonnegative integer edge lengths in expected $n^{1+o(1)}$ time on a
$\Theta(\log n)$-bit word RAM. This settles the almost-linear-time
question posed by Abboud, Mozes, and Weimann for this input class
and rules out an $\Omega(n^{1+\varepsilon})$ lower bound on
expected running time in the same model for any fixed $\varepsilon>0$.
\end{abstract}

\vfill
\noindent\begin{minipage}{\linewidth}
\small
\textbf{AI use statement}\par\smallskip
The curator determined the flow and structure of the presentation,
which new conceptual contributions and techniques to highlight,
and the choices of terminology, notation, writing style, and
typesetting. OpenAI Codex used GPT-6.3 Astra and GPT-6.2 Sol
to assist with the exposition. Supporting agents worked on
the local-certificate, partition, and weighted neighbor-sum
proofs. The primary agent integrated their edits, checked
citations and cross-references, and prepared and inspected the
LaTeX source, figures, and PDF.
\end{minipage}\par
\clearpage
\endgroup

\section{Introduction and main result}

\subsection{Exact planar diameter}

In an undirected graph with nonnegative edge weights, the
\EMPH{shortest-path distance} between two vertices is the
minimum total edge weight of a path joining them, or $+\infty$
if no such path exists. The \EMPH{diameter} is the maximum
of these distances over all vertex pairs.
For planar graphs with nonnegative weights, running a
shortest-path search from every vertex takes
$\softO(n^2)$ time, where $\softO$ hides polylogarithmic
factors~\cite{dijkstra}. Cabello used planar Voronoi diagrams
to obtain the first truly subquadratic bound,
$\softO(n^{11/6})$ expected time~\cite{cabello}.
Gawrychowski, Kaplan, Mozes, Sharir, and Weimann improved
it to deterministic $\softO(n^{5/3})$ time~\cite{gkm}.
Zheng and Prigan reached $\softO(n^{3/2})$ for weighted
planar digraphs~\cite{zp}.

Under the Orthogonal Vectors hypothesis, telling diameter two from
three in sparse unweighted graphs takes near-quadratic time in
the number of edges~\cite{ovdiam}. Geometry alone does
not remove this hardness. The same hypothesis rules out truly
subquadratic exact diameter for intersection graphs of planar
unit segments and axis-aligned unit cubes in three dimensions
~\cite{geomdiam,landscape2d,landscape3d}.

Zheng and Prigan use pseudoline envelopes in a recursive
$r$-division. At scale $r$ the division has $O(n/r)$ pieces of size
$O(r)$, each with $O(\sqrt r)$ boundary vertices
~\cite{frederickson,kms}. Consider one query at this scale.
For a source $s$ and $\Theta(r)$ sinks across a piece boundary
with $b$ vertices, the algorithm queries the $b$ distances from
$s$ to the boundary. An additively weighted Voronoi diagram uses
these distances to find the farthest sink, giving one upper
bound for all $\Theta(r)$ pairs. This works out to $\Theta(r/b)$
pairs per distance query. At the largest scale, there can be
$\Theta(n)$ sources and $\Theta(\sqrt n)$ boundary vertices.
Querying all those source-to-boundary distances costs
$\Theta(n^{3/2})$ queries, about $\sqrt n$ pairs per
query~\cite[Section~3.2]{zp}.
Whether $n^{3/2}$ could be beaten was unclear. Since Cabello's breakthrough,
a central question has been whether exact planar diameter can
be computed in near-linear time. Abboud, Mozes, and Weimann
posed it explicitly~\cite{amw}.

\subsection{Why probing can beat \texorpdfstring{$n^{3/2}$}{the three-halves exponent}}

We break the $n^{3/2}$ bound by using one shortest path to
bound many distances. In an ordered pair of vertices, call
the first vertex the \EMPH{source} and the second the
\EMPH{sink}. A \EMPH{probe} measures the distance between
a chosen source and sink. Let \EMPH{$M$} be the largest
distance measured so far and write $d$ for shortest-path
distance. A pair is \EMPH{unresolved} if we have yet to show
that its distance is at most $M$. If the shortest path probed
from $s$ to $t'$ passes through $z$, its prefix to $z$ certifies
$d(s,t)\le M$ for every sink $t$ with $d(z,t)\le M-d(s,z)$.
For example, if the paths from $s$ to a group of sinks all
pass through $z$, measuring the distance to the farthest sink
in that group bounds all their distances from $s$. We need to
choose which sinks to probe without knowing the farthest
ones, and which vertices to use for tests without scanning
the measured paths in full.

Sample a pair $(s',t')$ uniformly from the unresolved pairs.
The \EMPH{batch} probes from every source to $t'$ and
from $s'$ to every sink, at most $2n$ probes even when
$\Theta(n^2)$ pairs remain. To estimate
how many pairs it can resolve, draw a second unresolved pair
$(s,t)$ uniformly and independently. If the measured
paths from $s$ to $t'$ and from $s'$ to $t$ intersect, exchanging
their suffixes gives walks for $(s,t)$ and $(s',t')$. Their
total length is at most twice the updated maximum $M$, so at
least one has length at most $M$. Swapping the roles of the two
sampled pairs leaves the two measured paths unchanged. If the
paths intersect with probability \EMPH{$p$}, the batch supplies
an exchanged walk of length at most $M$ for the second pair
with probability at least $p/2$.

If we can record these bounds, each probe resolves
$\Omega(pn)$ pairs on average while $\Theta(n^2)$ remain.
Even $p=n^{-1/4}$ gives $\Omega(n^{3/4})$ pairs per probe,
compared with about $\sqrt n$ per boundary query. An expected
fractional decrease of $p/2$ per batch would take
$O(p^{-1}\log n)$ batches with high probability. That is
$O(n^{5/4}\log n)$ probes for $p=n^{-1/4}$ and $n^{1+o(1)}$
probes if $1/p$ is subpolynomial.

Three problems stand between this calculation and an algorithm.
First, find a usable bound from intersecting paths without reading
them in full. Second, group the unresolved pairs so that a batch
can exploit enough intersections or so that smaller problems can
be solved separately. Third, after a batch of probes, count the
pairs still unresolved and sample one uniformly for the next
batch. Several probes can establish the bound for the same pair,
so we need to count each newly resolved pair just once without
scanning the whole list of pairs. Section~\ref{sec:algorithm} makes these
three requirements precise and uses them to prove the time bound.

\begin{theorem}\label{thm:main}
For any fixed $C\ge 0$, the exact diameter of an $n$-vertex
undirected simple planar graph with integer edge lengths
in $[0,n^C]$ can be computed by a Las Vegas algorithm in
expected $n^{1+o(1)}$ time on a word RAM with
$\Theta(\log n)$ bits per word.
\end{theorem}

The algorithm draws on a broad range of the exact planar
distance toolbox. We use linear-time planar embedding
~\cite{boyer-myrvold}, recursive cycle separators~\cite{miller,kms},
and path slicing~\cite{reif,erickson-slicing}. The distance-query
structures use exact planar distance oracles~\cite{mp},
drainage perturbations~\cite{efl}, and multiple-source shortest
paths~\cite{klein,das}. To count unresolved pairs, we use
intervals of sites that pass a facial distance comparison,
envelopes of facial distance profiles~\cite{zp}, and additively weighted
planar Voronoi cells~\cite{cabello,gkm}. The progress proof
uses the Hanani--Tutte crossing parity of $K_{3,3}$
~\cite{hanani,tutte}.

The proof uses unique shortest paths. After the reductions
below, give each edge an independent uniform integer
perturbation in $[1,n^{24}]$. The isolation lemma and a union
bound over vertex pairs give unique shortest paths with
probability $1-O(n^{-20})$~\cite{mvv}. Encode each original
length and its perturbation in the high and low parts of an
$O(\log n)$-bit integer \EMPH{$w'_e$}, with enough low bits
to avoid a carry on any simple path. Integer division by the
common scale recovers the original distance. Write \EMPH{$G$}
for the perturbed graph and \EMPH{$d_G$} for its distance function.

For $n$ below a fixed threshold, run Dijkstra from every
vertex~\cite{dijkstra}. Otherwise return $+\infty$ if the
input is disconnected, and contract its zero-length
components if connected. Delete loops and keep only a
lightest edge among parallel edges. If one vertex remains,
return zero.
Attach two unit leaves to every remaining vertex, one source
and one sink. The maximum distance from a source leaf to a
sink leaf is the original diameter plus two.

\section{Proof of the diameter theorem}\label{sec:algorithm}

For nonempty sets \EMPH{$S$} of sources and \EMPH{$T$} of sinks, call
$S\times T$ a \EMPH{rectangle} with \EMPH{side size}
\EMPH{$N\coloneqq |S|+|T|$}. A \EMPH{call} is one invocation
of \textsc{Cover-Rectangle}$(S,T)$ in Figure~\ref{fig:coverage-round}.
It keeps the maximum $M$ of distances measured so far,
initially zero. A \EMPH{round} is one iteration of the
while loop: group the vertices, then either measure
a batch of distances and add tests or set aside subrectangles
for recursive calls.
When all pairs have a certified bound or are set aside,
return the maximum of $M$ and the answers of those calls.

The initial preparation computes the distances of $O(n)$
pairs directly and partitions the other pairs into rectangles
of total side size $n^{1+o(1)}$. Each rectangle gets a list of
small collections of paths and vertices for the tests in
Section~\ref{sec:site-test}. Preprocessing builds the local graphs
around those paths and their exact distance query structures
(Section~\ref{sec:local}), as well as the structures used to count
passing tests (Section~\ref{sec:counting}), in expected
$n^{1+o(1)}$ total time. We call a rectangle with these data
\EMPH{prepared}. Recursive subrectangles reuse the data with
their sources and sinks restricted.

\subsection{Certifying an upper bound}\label{sec:site-test}

In a probing round, each probe goes to a chosen vertex on
the opposite side of the rectangle. First measure all probe
lengths $q_1,\ldots,q_k$, then set
\[
  M\gets\max\{M,q_1,\ldots,q_k\}.
\]
Every new test in the round uses this updated value.

The preprocessing divides the plane graph into nested
\EMPH{regions}. It uses separating cycles, each made of at
most two shortest-path branches and a closing edge.
Consider a region $R$, with graph \EMPH{$G_R$}, and a
shortest path $P$ along one of these cycles with both sides
inside $R$. Suppose a probe from $s$ to $t'$ of
length \EMPH{$q\coloneqq d_G(s,t')$} first reaches $P$ at an
interior vertex $z$ before leaving $G_R$. Since $P$ is a
shortest path and shortest paths are unique, the probe follows
$P$ between its first and last contacts.

We will count passing sites along $P$ using their order on
one face. To expose that order, we put the two sides of
$P$ on the boundary of a new face.
To \EMPH{slice} $G_R$ along $P$, duplicate the edges and
interior vertices of $P$ and leave its endpoints shared.
Attach each edge incident to the interior of $P$ to
the copy on its side of the cut~\cite{reif,erickson-slicing}.
The resulting \EMPH{sliced graph} \EMPH{$H_{R,P}$}, or $H$
when $R,P$ are fixed, has two copies of $P$ bounding the
new face (Figure~\ref{fig:slit}). Call these copies its
\EMPH{banks}. The counting step uses this cyclic order to
represent sets of passing sites by intervals
(Section~\ref{sec:counting}). Preprocessing
builds $H_{R,P}$ once and all rounds and recursive calls
reuse it.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.92cm,y=.92cm,every node/.style={font=\small}]
  \node at (3.16,1.67) {Path $P$ in $G_R$};
  \fill[Blue!6,rounded corners=4pt] (0,-1.34) rectangle (6.32,1.34);
  \draw[gray] (1.88,0)--(1.50,.64)--(.98,.89)
              (3.16,0)--(3.49,.70)--(4.18,1.02)
              (4.46,0)--(4.90,-.65)--(5.49,-.92)
              (3.16,0)--(2.81,-.69)--(2.07,-.97);
  \draw[very thick,Blue] (.78,0)--(5.54,0);
  \foreach \x in {1.88,3.16,4.46}
    \fill[Blue] (\x,0) circle (1.5pt);
  \foreach \x/\lab in {.78/u,5.54/v} {
    \fill (\x,0) circle (2pt);
    \node[above] at (\x,0) {$\lab$};
  }
  \node[above left,inner sep=2pt] at (3.16,0) {$z$};

  \draw[gray,->,thick] (6.49,0)--(7.31,0);

  \begin{scope}[xshift=7.48cm]
    \node at (3.16,1.67) {Sliced graph $H$};
    \fill[Blue!6,rounded corners=4pt] (0,-1.34) rectangle (6.32,1.34);
    \coordinate (u) at (.78,0);
    \coordinate (v) at (5.54,0);
    \coordinate (zplus) at (3.16,.49);
    \coordinate (zminus) at (3.16,-.49);
    \draw[gray] (1.88,.37)--(1.50,.78)--(.98,.98)
                (zplus)--(3.49,.94)--(4.18,1.17)
                (4.46,-.35)--(4.90,-.81)--(5.49,-1.04)
                (zminus)--(2.81,-.93)--(2.07,-1.12);
    \filldraw[fill=white,draw=Blue,very thick]
      (u) .. controls (1.64,.54) and (2.76,.49) .. (zplus)
          .. controls (3.56,.49) and (4.68,.54) .. (v)
          .. controls (4.68,-.54) and (3.56,-.49) .. (zminus)
          .. controls (2.76,-.49) and (1.64,-.54) .. (u);
    \fill[Blue] (zplus) circle (1.5pt);
    \fill[Blue] (zminus) circle (1.5pt);
    \node[above left,inner sep=2pt] at (zplus) {$\widehat z_+$};
    \node[below right,inner sep=2pt] at (zminus) {$\widehat z_-$};
    \node at (3.16,0) {new face};
    \node[Blue,above] at (4.55,.47) {bank};
    \node[Blue,below] at (1.71,-.51) {bank};
    \foreach \p in {u,v} {
      \fill (\p) circle (2pt);
      \node[above] at (\p) {$\p$};
    }
  \end{scope}
\end{tikzpicture}
\caption{Slicing along $P$ separates the edges incident to its
interior on the two sides. The ends $u$ and $v$ stay shared.
Each interior vertex $z$ has two copies, one on each bank of
the new face.}
\label{fig:slit}
\end{figure}

Try the two copies $\widehat z_+$ and $\widehat z_-$ separately.
First suppose the probe stays in the region. Retain a copy
\EMPH{$\widehat z$} as a \EMPH{site} if the remaining
length is preserved, meaning $d_H(\widehat z,t')=d_G(z,t')$,
where \EMPH{$d_H$} is distance in $H$.

The \EMPH{spare length} is \EMPH{$\delta\coloneqq M-q$}.
For $\delta>0$, set the \EMPH{rounded allowance}
\EMPH{$\lambda\coloneqq 2^{\lfloor\log_2\delta\rfloor}$}, and set
$\lambda\coloneqq0$ if $\delta=0$. For positive $\delta$
we have $\lambda\le\delta<2\lambda$, so at least half the
spare length remains. In both cases,
\begin{equation}\label{eq:budget}
  \frac{M+q}{2}\le q+\lambda\le M.
\end{equation}
Rounding gives $O(\log n)$ distinct allowances because
the lengths are polynomially bounded integers.

At each retained site the probe records a \EMPH{coverage
test} for pairs from $s$. A candidate sink $t$ passes
this particular test if
\begin{equation}\label{eq:coverage}
  d_H(\widehat z,t)\le d_G(z,t')+\lambda .
\end{equation}
If $t$ is absent from $H$, the test fails. Otherwise follow
the prefix from $s$ to $z$, then the local route from
$\widehat z$ to $t$. The construction may add edges to
triangulate the graph. Each is longer than any distance in $G$
and hence longer than $M$, so the local route uses only edges
that project to $G$. The concatenation costs at most
$d_G(s,z)+d_G(z,t')+\lambda=q+\lambda\le M$.

For instance, suppose the probe takes $6$ units to reach
$z$ and $4$ more to reach $t'$. With $M=15$, the spare
length is $5$ and the rounded allowance is $4$. The right
side of \eqref{eq:coverage} is $8$. If the shortest route
in $H$ from $\widehat z$ to $t$ has length $7$, the test
passes and certifies $d_G(s,t)\le 6+7=13$.

If the probe leaves the region after $z$, let $pp'$ be its
first edge outside $G_R$. To choose the bank, check instead
that the route from $\widehat z$ to $p$ in $H$, followed by
$pp'$ and a shortest path from $p'$ to $t'$, has length
$d_G(z,t')$. Keep each copy that passes the applicable check.
The test for a candidate $t$ is still \eqref{eq:coverage}.
Section~\ref{sec:local} constructs the graphs and vertices
that preprocessing supplies for these checks.

The second test uses a designated vertex $v$ of $G$, called
a \EMPH{hub}. It checks $d_G(v,t)\le M-d_G(s,v)$ using
global distances and the full budget left after reaching
$v$. Dragan, Ducoffe, Habib, and Viennot call a set of
vertices an \emph{extended diameter certificate} if every
pair has a route through some vertex in the set whose length
is at most the diameter~\cite[Section~6]{ddhv}. The hub test
checks this route inequality for one pair at the current
bound $M$. A negative budget covers no pairs. If a site and a hub
test both use the same original vertex, the hub test can
also accept continuations that leave $H$ or require the
unrounded budget. The preparation supplies few hubs to
handle joins at marked vertices. The site tests handle
contacts along the banks, where comparisons can be batched
using the order on the face.

A pair is \EMPH{covered} if any recorded test from either
endpoint passes. The tests keep their budgets as $M$ grows,
so earlier certificates remain valid. The round preserves
the records and queries their combined effect without
enumerating candidate pairs. Figure~\ref{fig:coverage-round}
shows where test production fits in a call.

\begin{figure}[!ht]
\small
\centering
\internallinenumbers
\begin{algorithm}
\textul{\textsc{Cover-Rectangle}$(S,T)$}, with its preparation data\\
$M\gets0$, with no test records or rectangles set aside\\
while pairs remain and the round limit has not been reached:\+\\
partition the vertices and count the remaining pairs in each class\\
if the counts call for probing:\+\\
sample pairs in the chosen classes\\
measure the resulting probe lengths $q_1,\ldots,q_k$\\
$M\gets\max\{M,q_1,\ldots,q_k\}$\\
if path access fails: return failure\\
record the site and hub tests for each probe using $M$\-\\
else: record the smaller rectangles for recursive calls\-\\
if pairs remain: return failure\\
solve the rectangles set aside, propagating any failure\\
return the maximum of $M$ and the recursive answers
\end{algorithm}
\caption{The order of measurement and testing in a rectangle.
The loop uses aggregate queries about pairs neither covered nor set aside.
Section~\ref{sec:round-action} gives the rule for choosing the action.
If any call returns failure, use the fallback in
Section~\ref{sec:time-correctness}.}
\label{fig:coverage-round}
\end{figure}

\subsection{When two probe paths intersect}

The \EMPH{residual graph} has sides $S$ and $T$ and edge set
\EMPH{$E$}, defined by
\[
 E\coloneqq\{(s,t)\in S\times T:\ (s,t)
              \text{ is neither covered nor set aside}\}.
\]
Choose an edge $e'\coloneqq(s',t')$ of $E$. It supplies two
shared destinations. Probe $t'$ from every source with a
residual neighbor, and probe $s'$ from every sink with a
residual neighbor. Let \EMPH{$M^+$} be the maximum of the previous
$M$ and all distances measured by this batch. Use $M^+$
when setting the budget of each new test.

For a residual edge $e\coloneqq(s,t)$, the relevant probes
are $s\to t'$ and $t\to s'$. Write \EMPH{$Q_{s,t}$} for the
shortest path between $s$ and $t$, using its reversal for a
probe from $t$. The preparation gives a common plane drawing
of the paths in a rectangle, with fixed endpoint copies and
with each path's length preserved. We use intersection in
this drawing, where distinct copies of an original vertex
are distinct vertices.

If $Q_{s,t'}$ and $Q_{s',t}$ intersect, choose
their first common vertex in a fixed order of drawing
vertices. Exchanging their tails there gives one walk joining
$s$ to $t$ and one joining $s'$ to $t'$. The sum of their
lengths is $d_G(s,t')+d_G(s',t)$. For either of the two
probes, of length $q$, the other probe has length at most
$M^+$, so the shorter exchanged walk has length at most
$(q+M^+)/2$. By \eqref{eq:budget} with $M$ updated to
$M^+$, either probe has enough budget for such a walk.
We need to recover a passing local test by reading only
the first contacts with the listed paths and the first edges
outside the corresponding regions. We call the queries that
find these locations \EMPH{path access}.

\begin{lemma}[A test from two intersecting paths]\label{lem:local}
In a prepared rectangle, a probe measures its distance and
either produces polylogarithmically many coverage tests or
reports failure, all in $n^{o(1)}$ time.

Assume shortest paths are unique and path access succeeds.
For residual edges $(s,t)$ and $(s',t')$, generate tests
for the probes $s\to t'$ and $t\to s'$ using a common $M$
at least as large as both probe lengths. If the probe paths
intersect in the common drawing and the exchanged walk for
$(s,t)$ is no longer than the one for $(s',t')$, one of the
tests covers $(s,t)$.
\end{lemma}

The exact distance oracle of Mozes and Prigan supplies the
probe lengths~\cite[Theorem~1.1]{mp}. Queries with modified
edge lengths locate the contacts and exits. Rerouting the
exchanged walk at region boundaries shows why a test at one
of those locations suffices.

\subsection{Partitioning, probing, and setting rectangles aside}\label{sec:round-action}

One edge can supply the destinations for a whole batch, but
we need enough residual edges to benefit from that choice.
The proof relates pairs of edges by short walks in the
residual graph. If that graph has $k$ components of equal
edge count, two independent uniform edges land in the same
component with probability $1/k$. We partition the vertices
into \EMPH{classes} and seek an intersection guarantee within
classes that together contain most of the edges.

For a class $C$, put \EMPH{$S_C\coloneqq S\cap C$},
\EMPH{$T_C\coloneqq T\cap C$}, and
\EMPH{$E_C\coloneqq E\cap(S_C\times T_C)$}. For nonempty $E_C$,
write \EMPH{$p_C$} for the probability that $Q_{s,t'}$
and $Q_{s',t}$ intersect in the common plane drawing when
$(s,t)$ and $(s',t')$ are independent uniform edges of $E_C$.

Write \EMPH{$L\coloneqq\lceil\log_2(2n)\rceil$} and
\EMPH{$W\coloneqq2^{\lceil\sqrt L\rceil}$}. The partition uses
residual-graph walks of length
\EMPH{$\ell_{\mathrm{walk}}\coloneqq2L^{24}W^8+1$}.
Both $W$ and $\ell_{\mathrm{walk}}$ are subpolynomial in $n$,
since their logarithms are $O(\sqrt L)$.

\begin{lemma}[Classes with an intersection guarantee]\label{lem:progress}
Assume shortest paths are unique and path access succeeds in a
prepared rectangle with $E\ne\varnothing$. There is a randomized
partition procedure for which the expected number of residual
edges between classes or in classes with
$p_C<c/\ell_{\mathrm{walk}}^2$ is at most $|E|/(2W)$,
for an absolute constant $c>0$.
\end{lemma}

The Hanani--Tutte parity argument for $K_{3,3}$ forces
an intersection among paths associated with steps of
residual-graph walks~\cite{hanani,tutte}. A walk started
with probabilities proportional to degree traverses a
uniform edge at each step. When its endpoint is nearly
independent of its start, we can transfer the intersection
guarantee to two independent uniform edges.

A call begins with all pairs present, and each round begins
with $E\ne\varnothing$. Compute the partition and the number
of residual edges in each class. Fix
\EMPH{$K_{\mathrm{class}}\coloneqq2^{\lceil L^{3/4}\rceil}$}.
A class is \EMPH{small} if it has at most
$N/K_{\mathrm{class}}$ vertices, where $N$ is the side size
at the start of the call. The round then takes one of two
actions.

\begin{itemize}
\item If the small classes contain at least a $1-1/W$
fraction of $E$, set aside every nonempty rectangle
$S_C\times T_C$ of a small class $C$ and solve it in a separate
call. Remove its remaining pairs from the parent's $E$.
The child maximizes over all of $S_C\times T_C$. Pairs
already covered or assigned to another child can be included
because the parent takes a maximum.
\item Otherwise, sample one edge $(s',t')$ uniformly and
independently in each large class with an edge. In that class
probe $t'$ from each source with a neighbor there, and probe
$s'$ from each sink with a neighbor there. Measure all the
round's probes before updating $M$ and recording their tests.
There are at most $K_{\mathrm{class}}$ large classes.
\end{itemize}

To sample an edge of a nonempty $E_C$, first choose $s'\in S_C$
with probability $\deg_C(s')/|E_C|$, where \EMPH{$\deg_C(s')$}
is its degree in $E_C$. Then choose one of its neighbors in
$E_C$ uniformly. Each edge has probability
$(\deg_C(s')/|E_C|)/\deg_C(s')=1/|E_C|$.

\subsection{Implementing a round with neighbor sums}\label{sec:neighbor-queries}

The residual edge set is represented by the recorded tests
and the rectangles already set aside. A \EMPH{coloring}
assigns a label to every vertex, with equal labels specifying
a class. To record a set-aside round, store one coloring in
which each small class has its own label and each vertex
outside the small classes has a distinct fresh label. Exactly
the pairs of equal color are set aside by that record.
Appending $k$ tests costs $O(k)$ time, and storing one such
coloring costs $O(N)$ time.

Given signed integer weights $f:T\to\mathbb Z$ and a coloring
\EMPH{$\chi$} of $S\cup T$, write \EMPH{$N_\chi(s)$} for the residual
neighbors of $s$ with color $\chi(s)$. For a set of sinks $U$,
put \EMPH{$f(U)\coloneqq\sum_{t\in U} f(t)$}. The query returns
the \EMPH{weighted neighbor sum} $f(N_\chi(s))$ for every source
$s$. With no color restriction, use the full residual neighbor
set \EMPH{$N(s)$}.
The coloring $\chi$ filters the current query. The previously
recorded set-aside colorings are part of the definition of
$E$. We can also give weights on $S$ and query at every sink.

\paragraph{Count edges with unit weights.}
Set $f(t)=1$ for all $t\in T$. With a constant coloring
the query gives all residual degrees on $S$, and summing
them gives $|E|$. With the class coloring the same weights
give $\deg_C(s)$ at $s\in S_C$, and summing over $S_C$
gives $|E_C|$. The reverse query gives the degrees on $T_C$.

\paragraph{Sample a neighbor with prefix weights.}
After sampling $s'\in S_C$, fix an order
\EMPH{$t_1,\ldots,t_{|T|}$} of $T$. To choose a uniform
neighbor, draw an integer $r$ uniformly from
$\{1,\ldots,\deg_C(s')\}$. This is its \EMPH{rank} among
the neighbors of $s'$ in the order on $T$. To find it
without listing the neighbors, use the class coloring $\chi$
and give weight one to the prefix \EMPH{$T_j\coloneqq\{t_1,\ldots,t_j\}$}
and zero elsewhere. Binary search finds \EMPH{$j^\star$}, the
least $j$ with $|N_\chi(s')\cap T_j|\ge r$, and returns $t_{j^\star}$.
This uses $O(\log N)$ queries per sampled neighbor and
$O(K_{\mathrm{class}}\log N)$ in a probing round. For instance, if the neighbors
are $t_2,t_5,t_9$ and $r=2$, the count first reaches $2$ at
$j^\star=5$.

\paragraph{Compute the partition with walk scores.}
Each walk update averages the scores of a vertex's residual
neighbors in its class. A query supplies the sum and the degree
supplies the divisor. The implementation uses $O(\log n)$-bit
integer weights and alternates the direction of the queries.
Section~\ref{sec:counting} implements these queries on the
prepared graphs and the test records.

\begin{lemma}[Weighted neighbor sums]\label{lem:sums}
In a prepared rectangle, one query with $O(\log n)$-bit
signed integer weights returns all weighted neighbor sums
exactly in expected $Nn^{o(1)}$ time, with or without a
same-color restriction, provided the call's records contain
at most $2^{O(L^{3/4})}$ distinct probe destinations,
$2^{O(L^{3/4})}$ tests at any vertex, and
$O(\sqrt L)$ set-aside colorings. Under these record bounds,
the partition procedure of Lemma~\ref{lem:progress} uses
$n^{o(1)}$ such queries and $Nn^{o(1)}$ additional work.
\end{lemma}

Several tests can cover the same pair. Section~\ref{sec:counting}
shows how to count each covered pair once, even when the tests
overlap. The round analysis below shows that every call
meets the record bounds in Lemma~\ref{lem:sums}.

\subsection{How many edges a round removes}

Fix the state at the start of a round and its partition.
Consider a large class $C$ with $E_C\ne\varnothing$ in a
probing round. Let $e'\coloneqq(s',t')$ be its sampled edge.
Fix the samples in the other classes and use the round's
updated $M$ for all tests. For this calculation let $e$
be a second independent uniform edge of $E_C$. Let
$E_C^{\mathrm{after}}(e')$ be the edges of $E_C$ left after
the tests produced by the probes in $C$. For fixed $e'$,
the chance that $e$ is covered is the fraction of $E_C$
that those tests remove. Averaging over $e'$ gives
\begin{equation}\label{eq:batch-progress}
 \frac{\mathbb E_{e'}[\,|E_C|-|E_C^{\mathrm{after}}(e')|\,]}
 {|E_C|}
   =\Pr_{e,e'}[\,e\text{ is covered by the probes in }C\,].
\end{equation}
The event that $Q_{s,t'}$ and $Q_{s',t}$ intersect has
probability $p_C$. Swapping $e$ and $e'$ preserves that
event and the chosen common vertex. In at least one of the two
orders, the exchanged walk for the edge being tested is
no longer than the other walk. The two orders may give
different updates to $M$, but each includes both crossed probe
lengths. In the order with the shorter walk for $e$,
Lemma~\ref{lem:local} gives a passing test. Thus the
expected fraction removed in \eqref{eq:batch-progress}
is at least $p_C/2$.

Let \EMPH{$Z$}
count edges between classes or in classes without the
intersection bound of Lemma~\ref{lem:progress}. In a probing
round, the large classes with the bound hold at least
$|E|/W-Z$ edges. Their edge sets are disjoint, so their
expected contributions add. A set-aside round removes
at least $(1-1/W)|E|\ge |E|/2$ edges directly. In either
case, conditional on the partition, the expected decrease
is at least a constant times
$(|E|/W-Z)/\ell_{\mathrm{walk}}^2$. Averaging over the
partition and using $\mathbb E Z\le |E|/(2W)$ gives an
expected fractional decrease of
$\Omega(1/(W\ell_{\mathrm{walk}}^2))$.

\subsection{Total time and correctness}\label{sec:time-correctness}

For every run, $M$ is a lower bound on the maximum in the
rectangle. Every verified test certifies a distance of at most
$M$, and every pair set aside belongs to a recursive call.
Once no pair remains, the maximum of $M$ and the recursive
answers is therefore exact. A failure triggers the fallback,
which computes the original diameter by Dijkstra searches
from all vertices~\cite{dijkstra}.

Set the per-call round limit \EMPH{$K_{\mathrm{round}}$} to
$O(W\ell_{\mathrm{walk}}^2 L)$ with a sufficiently large
constant. Fix preprocessing on which shortest paths are unique
and path access succeeds for every pair. Each round then
decreases the conditional expected edge count by a fraction
$\Omega(1/(W\ell_{\mathrm{walk}}^2))$. Counting finished calls
as having zero edges, the factor $L$ brings the expected count
from at most $n^2$ to $n^{-20}$. By Markov's inequality the
probability that any edge remains is at most $n^{-20}$ per call,
conditional on its input.

Each probing round uses at most $2K_{\mathrm{class}}$
destinations, so the distinct destinations among all the
records in this call number at most
\[
  2K_{\mathrm{class}}K_{\mathrm{round}}=2^{O(L^{3/4})}.
\]
Here $K_{\mathrm{round}}=2^{O(\sqrt L)}$. Each vertex
makes at most one probe per round, with polylogarithmically
many tests per probe. Each set-aside round reduces $|E|$
by a factor of at least $W$, so a call stores at most
$O(L/\log W)=O(\sqrt L)$ set-aside colorings. This verifies
all three record bounds in Lemma~\ref{lem:sums}.

In each set-aside round the child side sizes sum to at most
$N$, and each is at most $N/K_{\mathrm{class}}$. Hence the
recursion has $O(L^{1/4})$ levels and total side size descended
from a call of size $N$ at most
\[
 N(O(\sqrt L))^{O(L^{1/4})}=Nn^{o(1)}.
\]
The round count, queries per round, and probes per vertex
are subpolynomial. The expected time outside recursive
calls is $Nn^{o(1)}$ per call. Including preparation, the
total is
\[
 n^{1+o(1)}+n^{o(1)}\sum_{\text{calls}}N=n^{1+o(1)}.
\]

The record and call bounds hold on every run. Nonuniqueness
or path-access failure has probability $O(n^{-20})$. On
successful preprocessing, sum the conditional round-limit
failure bounds over the at most $n^{1+o(1)}$ calls. Thus the
fallback costs negligible time in expectation. Include the
directly evaluated pairs in the final maximum, recover its
original length by integer division, and subtract two for
the added leaves.
This proves Theorem~\ref{thm:main}.

\section{Local certificates at every scale}\label{sec:local}

To prove Lemma~\ref{lem:local}, we follow the exchanged walk
through the region hierarchy until a hub or a contact with a
shortest-path segment gives a passing test. The geometry
identifies what a probe needs to report. We then recover these
reports using an exact distance oracle.

\subsection{Regions and rectangle data}

Fix a plane embedding~\cite{boyer-myrvold} and a shortest-path
tree rooted at a nonterminal. Triangulate by adding a center
to each face and joining it to each corner with edges longer
than the sum of the original lengths. Attach each center to
the tree by a spoke at a nonterminal corner. Such a corner
exists because every face incident to a terminal leaf also
contains its neighbor. The terminals therefore remain leaves
in the extended tree. The duals of the non-tree edges form the
\EMPH{dual tree} on the triangles, of maximum degree three.
Deleting a dual tree edge separates the triangles on either
side of its \EMPH{fundamental cycle}: the corresponding primal
edge and the tree path between its endpoints. That tree path
follows two branches from the lowest common ancestor to the
endpoints. The original portion of each branch is a shortest
path in $G$~\cite{miller,kms}.

A region $R$ is a connected set of triangles in the
dual tree, and $G_R$ consists of their edges and vertices.
A \EMPH{hole} of $G_R$ is a face containing omitted triangles.
An \EMPH{exit in the dual tree} joins a triangle of $R$ to
one outside $R$. We use the fundamental cycles of these
exits as the boundary cycles of $R$. Each boundary edge of
$G_R$ belongs to at least one such cycle.

Set \EMPH{$J\coloneqq\lceil\log L\rceil$} and
\EMPH{$B\coloneqq2^{\lceil L/J\rceil}$}. To form the children
of a nonsingleton region $R$, root its dual subtree and
visit its vertices in postorder. Whenever a remaining
subtree has at least $\max\{1,\lfloor |R|/B\rfloor\}$
vertices, mark its root and remove that subtree from the
count at all ancestors. Also mark the branch vertices of
the minimal subtree spanning the marked roots. The
children are the marked singletons and the connected
components left by removing all the marks.

Assign each terminal to an incident triangle. Contract the
children of a parent to a tree and recursively delete edges
that balance the number of children in the two components.
Each deletion forms two rectangles, one for the sources in
each component and the sinks in the other. Omit rectangles
with an empty side. The fundamental
cycle of the deleted edge is the rectangle's
\EMPH{separating cycle}. Pairs assigned to the same child
are handled within that child, and pairs assigned to a
singleton triangle are handled individually. Each rectangle
thus comes with a chain of regions from the root to the
parent where it is formed. A \EMPH{stage} is a descent
from a parent to a child on this chain or the examination of
the rectangle's separating cycle at the last parent.

Collect the parent's boundary cycles and either the child's
boundary cycles or the rectangle's separating cycle. Mark the
closing-edge endpoints, artificial vertices, branch endpoints,
and endpoints of branch intersections. The marked vertices of
$G$ are the hubs. A terminal on a cycle is an endpoint of
a branch because it is a leaf of the extended tree.
Between consecutive marks, each side of an open segment
has constant region membership. For each segment with an
interior vertex and with the parent $R$ on both sides, list
its closure $P$ and construct $H_{R,P}$ by slicing as in
Section~\ref{sec:site-test}. Its two banks keep the endpoints
of $P$ in common, so the graph stays connected. Slicing
also keeps the old holes and their boundary corners.

Every vertex of such an open segment is interior to $R$.
Indeed, an incident parent boundary edge would belong to a
branch ending there or to one whose intersection with the
segment ends there, and either event makes the vertex a mark.
The same argument for the child ensures that the sides
belonging to it stay fixed at interior vertices of the segment.

\begin{restatable}[Region hierarchy]{lemma}{LocalRegionHierarchy}
\label{lem:local-hierarchy}
The construction partitions the source--sink pairs into
$O(n)$ individual pairs and rectangles of total side size
$n^{1+o(1)}$. Each rectangle has $O(J)$ stages with
$J^{O(1)}$ hubs and sliced graphs in all. The total size of
the distinct sliced graphs and the time to construct the
hierarchy and those graphs are $n^{1+o(1)}$.
\end{restatable}

\subsection{Probe tests and the common drawing}

At each stage, a probe from $a$ to $d$ uses the listed hubs
and seeks its first contact $z$ with the interior of each
listed path $P$ before leaving $G_R$. Check that the
reported $z$ is interior to $P$ and satisfies
$d_G(a,z)+d_G(z,d)=d_G(a,d)$. Then try both bank copies
$\widehat z$ in $H\coloneqq H_{R,P}$. If the probe stays
in $G_R$, check that $d$ is in $H$ and test
$d_H(\widehat z,d)=d_G(z,d)$. Otherwise the \EMPH{exit edge}
$pp'$ is the first probe edge outside $G_R$. Verify that the
reported oriented edge has tail in $G_R$, is outside $G_R$,
and leaves through the reported corner of a hole there.
The tail lies on the boundary of $G_R$, so it has a single
copy in $H$. Test
\begin{equation}\label{eq:witness}
  d_H(\widehat z,p)+w'_{pp'}+d_G(p',d)=d_G(z,d).
\end{equation}
A failed check of a reported contact or exit signals failure.
For each bank copy that passes its distance check, record the
site, $d$, and, for an exit, its edge and corner together with
the hole. Its test uses the budget in \eqref{eq:coverage}.
These checks ensure that the stored test and its exit data
remain valid even if shortest paths tie.

To define the common drawing for a rectangle, take the two
closed sides of its separating cycle and join
corresponding boundary copies with a matching of zero-length
edges in the intervening annulus. The terminal copies are
on the sides of their assigned triangles. A shortest path
meets the cycle in at most two runs of consecutive vertices
and edges, with a possible gap between them. If there is
a gap on the destination's side, use the matching edge
before the gap. If there is a gap on the starting side,
use one after the gap. For a single run, choose one
matching edge on that run. Fix these choices once for each
source--sink pair and use the same drawing for a reversed
probe. The drawing is used only in the proof. The algorithm
queries distances in $G$ and the sliced graphs.

\begin{restatable}[A witness for a short exchange]{lemma}{LocalExchangeWitness}
\label{lem:local-exchange}
When shortest paths are unique, the common drawing is plane
and preserves the length of each chosen shortest path.
Suppose $Q_{s,t'}$ and $Q_{s',t}$ intersect in this drawing.
Let \EMPH{$\ell_{\mathrm{swap}}$} be the length of the exchanged
walk for $(s,t)$. A listed hub $v$ satisfies
$d_G(s,v)+d_G(v,t)\le\ell_{\mathrm{swap}}$, or one of the
probes $s\to t'$ and $t\to s'$ has a verified site
$\widehat z$ with
$d_G(a,z)+d_H(\widehat z,b)\le\ell_{\mathrm{swap}}$.
Here $a$ is the probe's start and $b$ is the other endpoint
of the pair.
\end{restatable}

\vspace{-.55\baselineskip}
\begin{restatable}[Access to the probe paths]{lemma}{LocalPathAccess}
\label{lem:local-access}
After expected $n^{1+o(1)}$ preprocessing, exact distance
queries in $G$ and the sliced graphs take polylogarithmic
time. In $n^{o(1)}$ time, a probe reports failure or returns
its listed contacts and, for each region it
leaves, its first exit edge and the exit corner and hole.
When shortest paths are unique, all probes report these
locations correctly except with probability $O(n^{-20})$.
\end{restatable}

\begin{proofof}{Lemma~\ref{lem:local} and the local preparation bound}
Use Lemmas~\ref{lem:local-hierarchy} and~\ref{lem:local-access}
to construct the region data and query structures in
expected $n^{1+o(1)}$ time, including the exact distances
for the individual pairs. Each probe has only
polylogarithmically many hubs and sites to check. The path
reports and exact queries measure the probe and prepare
its tests in $n^{o(1)}$ time.

For the shorter exchange, the two-probe bound and \eqref{eq:budget} give
$\ell_{\mathrm{swap}}\le q+\lambda\le M$ for either probe,
where $q$ and $\lambda$ are that probe's length and
allowance. The hub in Lemma~\ref{lem:local-exchange}
therefore gives a passing test if its hub case applies.
In the site case, the prefix check gives
$q+\lambda-d_G(a,z)=d_G(z,d)+\lambda$. Subtracting the
prefix length from the exchange bound leaves exactly the
budget of \eqref{eq:coverage}. A verified test certifies
its stated bound even if shortest paths are nonunique.
\end{proofof}

\subsection{Size and construction time of the hierarchy}

\LocalRegionHierarchy*

\begin{proof}
Each boundary edge of $G_R$ separates a triangle of $R$
from one outside. The dual tree path between those
triangles contains an exit of $R$, whose fundamental
cycle contains the boundary edge. Each outside component
of the dual tree lies inside one hole, so the number of
holes is at most the number of exits.

The marks from the postorder pass charge disjoint sets of
at least $\max\{1,\lfloor |R|/B\rfloor\}$ triangles, so
there are $O(B)$ of them. The branch vertices of the
spanning subtree add at most as many. Deleting a mark in
a tree of maximum degree three adds at most two
components. Each unmarked component has at most two exits
toward the marks, since three exits would force a marked
branch vertex within it. A singleton has at most three
exits. Thus there are $O(B)$ children and each has only
constantly many exits inside the parent. The largest
remaining subtree at an unmarked root was smaller than
the marking threshold. This and the singleton case give
the required shrinkage, to size at most
$\max\{1,\lfloor |R|/B\rfloor\}$. The hierarchy has
$O(J)$ levels, and each region inherits only $O(J)$ exits
across its chain.

The tree of children has maximum degree three. At a
centroid, cutting the largest incident branch gives a
constant-fraction separation when there is more than one
child. This guarantees $O(\log(2B))$ edge deletions involving a
given terminal at each hierarchy level. Each leaf triangle
contains only constantly many assigned terminals, so the
individual pairs number $O(n)$. Summing the rectangles'
side sizes gives $O(nJ\log(2B))$.

At each stage there are $O(J)$ cycles, each given by at
most two branches of the extended tree and a closing edge.
Ancestor queries locate the endpoints of branch intersections,
so there are $J^{O(1)}$ marks and segments. Test a segment's
two sides using the region labels of the triangles incident
to one of its edges. Build each sliced graph from the
parent's retained triangle incidences.

To identify exit corners, give each oriented edge at a
vertex its position in the cyclic order of the triangulated
graph. In $G_R$, two consecutive retained edges at a vertex
delimit a corner and the interval of omitted positions in it.
Tracing the faces of $G_R$ labels each such interval by its
hole. An exit's position identifies the interval by binary
search. The lists take $\softO(|R|)$ time to build.

There are $O(B)$ choices of child or separating cycle per
parent, and the parents at one level have $O(n)$ triangle
incidences in total. Over the hierarchy the construction
time and sliced-graph sizes are bounded by
$\softO(nBJ^{O(1)})=n^{1+o(1)}$.
\end{proof}

\subsection{Find the witness for an exchanged walk}

\LocalExchangeWitness*

\begin{proof}
The two shortest-path branches of the separating cycle each
intersect a probe in at most one contiguous segment. The
closing edge adds no interior vertices. Thus the probe has
at most two portions on the cycle, and any gap between them
lies on one side. The prescribed transfer keeps the gap on
that side. The matching of boundary copies is noncrossing
and the transfer adds zero length.

\paragraph{The site test.}
Let $z$ be a probe's first contact with the interior of a
listed path $P$ before leaving the parent $R$. It suffices
to find a copy $\widehat z$ in $H_{R,P}$ from which the
exchanged continuation to $b$ has length at most
$\ell_{\mathrm{swap}}-d_G(a,z)$ and the measured continuation
lifts up to its endpoint or its first edge outside $G_R$.
The latter continuation verifies the copy: a shorter route
in either check would avoid the auxiliary edges and project
to a shorter walk to the measured endpoint, appending the
same exit and suffix if needed.

\paragraph{Descent to a child.}
Project the original exchange into $G$. Maintain a walk of
length at most $\ell_{\mathrm{swap}}$ in the current parent.
It consists of two probe prefixes joined either at their
original common vertex in the drawing or by a shortest-path
segment on the parent boundary. Keep the original drawing
vertex in the first case and the boundary segment in the
second, even if the boundary join has length zero. If the
walk visits a marked vertex $v$, its two subwalks to $v$
give the hub bound.

Before descending to $R'$, also allow joins along boundary
segments of this stage contained in $G_R$. Among walks in
$G_R$ within the length bound, minimize the total number
of edges in the two prefixes. Use the hub bound if this
walk contains a mark. Otherwise, if both prefixes stay in
$G_{R'}$, so does their join. A boundary join has the child
on one side at its endpoints and hence throughout the
segment, so it lies on the child boundary.

Otherwise take the first edge of a prefix outside $G_{R'}$.
Its unmarked tail lies on a listed path $P$ with
$R'$ on one side and $R\setminus R'$ on the other. On a
shared parent and child boundary, the child would occupy
the only side present in the parent and there could be no
such departure. If the other prefix touches $P$, truncate
the two prefixes at the departure vertex and at the other
contact and join them along $P$. This cannot increase the
length, since $P$ is a shortest path, and deletes at least
the first edge outside $G_{R'}$, contrary to minimality
(Figure~\ref{fig:join}). The connector
avoids the interior of $P$ as well: distinct open segments
are disjoint, and a connector on $P$ would put the other
prefix on it.

By uniqueness the exiting prefix follows the shortest path
$P$ from its first contact $z$ to the departure and cannot
return to $P$ after departing. The exchanged continuation cannot
return either, since the connector and other prefix avoid
$P$. Both continuations therefore lift from the copy
$\widehat z$ facing the departure. Apply the site test above.

\paragraph{At the rectangle's separating cycle.}
If the surviving walk contains a hub, use the hub bound.
Otherwise choose the side of the original common vertex
in the drawing, or the side of the boundary join if that
join is off the cycle. If the boundary join is on the cycle,
choose the side that belongs to the parent along that
segment. Both prefixes arrive at the segment from that side.
They cannot enter along the cycle from another segment
without visiting a mark.

Let $b$ be the terminal on the chosen side and $a$ the
opposite terminal. The lifted probe from $a$ transfers
to the chosen side at a vertex $x$ by the time it reaches the
join. The prefix from $b$ reaches the join on its starting
side, allowing the final run on a shared boundary segment to
be read on that side. Thus the original suffix from $x$ and
the exchanged continuation to $b$ both lift on the chosen
side. In the exchanged walk, the maximal run along the
cycle containing $x$ stays within one open segment because
the walk has no marks. The edge entering this run is on
$a$'s side and the edge leaving it is on $b$'s side, both
in $G_R$. The segment therefore has the parent on both
sides, so its closure is a listed path $P$. The first contact $z$ with
$P$ is still in the parent, and uniqueness forces the probe
from $z$ to $x$ to follow $P$. Use the bank facing the chosen
side for this subpath and the two continuations
(Figure~\ref{fig:final-bank}). The site test gives the witness.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]
  \fill[Blue!6] (0,0) rectangle (7.25,1.2);
  \fill[BrickRed!5] (0,-1.05) rectangle (7.25,0);
  \draw[gray] (.2,0)--(7,0);
  \draw[very thick,Blue] (2.1,0)--(5.12,0);
  \draw[Blue,thick] (.72,.8) to[bend left=9] (2.1,0);
  \draw[Blue,thick] (6.58,.8) to[bend right=9] (5.12,0);
  \draw[BrickRed,thick,dashed] (2.1,0) to[bend right=9] (3.63,-.77)
    to[bend right=9] (5.12,0);
  \foreach \x/\y in {.72/.8,6.58/.8,2.1/0,5.12/0,3.63/-.77}
    \fill (\x,\y) circle (1.5pt);
  \node[left] at (.72,.8) {$s$};
  \node[right] at (6.58,.8) {$t$};
  \node[above] at (3.63,0) {$P$};
  \node[below] at (3.63,-.77) {intersection};
  \node[above] at (3.63,.86) {child side};
\end{tikzpicture}
\caption{If both probe prefixes touch $P$, the bold
geodesic segment replaces the dashed detour without
increasing the length. This contradicts minimality when
one prefix uses a child exit beyond its contact.}
\label{fig:join}
\end{figure}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]
  \fill[Blue!6] (0,0) rectangle (9,1.65);
  \fill[BrickRed!5] (0,-1.05) rectangle (9,0);
  \draw[gray] (.25,0)--(8.75,0);
  \draw[Blue!55,very thick] (1.5,0)--(6.1,0);
  \draw[Blue,thick] (.85,-.68) to[bend left=9] (2.35,0);
  \draw[Blue,thick,->] (2.35,0)--(4.7,0);
  \draw[Blue,thick] (4.7,0) to[bend left=15] (5.95,.86);
  \draw[Blue,thick,->] (5.95,.86) to[bend left=12] (7.8,.81);
  \draw[BrickRed,thick,->] (5.95,.86) to[bend left=12] (6.94,1.33);
  \foreach \x/\y in {.85/-.68,2.35/0,4.7/0,5.95/.86,7.8/.81,6.94/1.33}
    \fill (\x,\y) circle (1.5pt);
  \node[below left] at (.85,-.68) {$a$};
  \node[above] at (2.35,0) {$z$};
  \node[below] at (4.7,0) {transfer $x$};
  \node[below] at (5.95,.83) {join};
  \node[right] at (7.8,.81) {$d$};
  \node[right] at (6.94,1.33) {$b$};
  \node[above] at (3.45,0) {$P$};
  \node at (2.0,1.28) {chosen side};
\end{tikzpicture}
\caption{The measured probe follows the blue route. The
exchanged walk follows it to the join, then continues in red to
$b$. Both continuations from $z$ use the bank on the chosen side.}
\label{fig:final-bank}
\end{figure}

\subsection{Read contacts and exits from distance queries}\label{sec:path-reports}
\LocalPathAccess*
\begin{proof}
Mozes and Prigan~\cite[Theorem~1.1]{mp} give an exact
planar distance oracle with near-linear preparation and
polylogarithmic query time. Build it on $G$ and on each
distinct sliced graph $H_{R,P}$. All lengths use
$O(\log n)$ bits. For these distance queries, parallel
edges can be replaced by a minimum-length edge. By
Lemma~\ref{lem:local-hierarchy}, the sum of the sliced-graph
sizes is $n^{1+o(1)}$, so all these oracles cost expected
$n^{1+o(1)}$ time to build. For every oracle, including the
modified-length oracles below, minimize its input length,
then hop count, then the sum of the signed dart weights in
the drainage perturbation of Erickson, Fox, and
Lkhamsuren~\cite[Corollary~3.5]{efl}. The drainage uses
polynomially bounded integers. Encode these priorities by
scales that dominate the total of all lower-priority terms
on any simple path, and return only the input-length
component. The additional tie-breaking is internal to each
oracle and leaves $d_G$ and $d_H$ unchanged.

\paragraph{Path sums from distance queries.}
To find the first contact and the first edge outside a region,
we will test prefixes of the probe by binary search. For an
integer edge function $\varphi(e)$ of polynomial magnitude
at most $A$, build a separate oracle with lengths
\EMPH{$w_\varphi(e)\coloneqq \sigma w'_e+\varphi(e)$}, where
$\sigma\coloneqq4|V(G)|(A+1)+1$ for an integer bound $A$.
Write \EMPH{$d_\varphi$}
for the distance under these lengths. The scale preserves
the optimum for $w'_e$, so with unique shortest paths
\[
  d_\varphi(u,v)-\sigma d_G(u,v)
    = \sum_{e\in Q_{u,v}} \varphi(e)
\]
for the shortest path $Q_{u,v}$ between any two vertices.
For a sum of values on vertices, give each edge the sum of
the values at its ends. Add back the query endpoints' values
and divide by two.

\paragraph{Find a vertex by its position on the path.}
Sample vertices at dyadic rates, as in shortest-path
sampling~\cite{zwick}. Build oracles to query a path's hop
count and, for each sample, the count and sum of sampled
vertex identifiers on that path. At rate about $1/k$ for a path of $k\ge2$
edges, there is a constant probability that the sample
hits exactly one path vertex and that vertex lies in the
middle half. A count of one makes the sum its identifier,
the usual singleton recovery test~\cite{cormode}.
With $O(\log n)$ independent samples per rate, a union
bound covers every vertex pair except with probability
$O(n^{-20})$. Verify distance and hop-count additivity
and check that the sample lies in the middle half. Recurse on
the subpath containing the requested position until it is an
endpoint, or report
failure if no proposed vertex passes the checks.

\paragraph{Find the first edge outside a region.}
At the depth of $R$, give each triangle the number of its
region, carrying singleton regions forward as needed.
Let $i_e,j_e$ be the region numbers of the triangles
incident to edge $e$. Use the five coefficients of
$(y-i_e)^2(y-j_e)^2$ as five separate edge measurements.
Their sums on a path prefix give the coefficients of the
sum of these polynomials. Evaluating at the number of $R$
gives a nonnegative value that vanishes exactly when every
edge on the prefix belongs to $G_R$. Binary search finds
the first edge where that condition fails. Check the
reported edge against $G_R$ and look up its position at
the tail in the stored corner intervals to identify its hole.

\paragraph{Find the first contact with a segment.}
Search only the prefix before the first edge outside
$G_R$. At a fixed depth, number the listed open segments
within each parent. For each index, use one vertex indicator
for the union of the corresponding open segments over all
parents at that depth. These segments consist of interior
vertices, so a prefix in $G_R$ cannot hit a segment from a
different parent. A positive sum therefore detects a contact
with the desired segment, and binary search finds the first.
The $O(BJ^{O(1)})$ indices per parent and $O(J)$ depths
require only $n^{o(1)}$ oracles.

The $n^{o(1)}$ oracles take expected $n^{1+o(1)}$ time to build.
A probe takes $n^{o(1)}$ time, including membership checks
and verification of \eqref{eq:witness} with unmodified distances.
\end{proof}

\section{Partition into classes with an intersection guarantee}\label{sec:progress}

To prove Lemma~\ref{lem:progress}, we need most residual edges
to lie in classes with a useful intersection probability. Mixing
gives that probability. When a class fails to mix, we split it
using a rule that separates sources and rarely cuts a residual edge.

In a class $C$ with $E_C\ne\varnothing$, let \EMPH{$\Pi$}
be the transition matrix of the walk that chooses a uniform
neighbor within $C$. The walk uses vertices of positive
degree within the class. Let \EMPH{$\pi_S$} and
\EMPH{$\pi_T$} be the degree-proportional distributions on
the two sides of $C$. They give a vertex $v$ probability
$\deg_C(v)/|E_C|$ on its side, where $\deg_C(v)$ is its
degree in $E_C$. Call the class \EMPH{well-mixed} when
\begin{equation}\label{eq:well-mixed}
 \mathbb E_{s\sim\pi_S}
 \bigl\|\Pi^{\ell_{\mathrm{walk}}}(s,\cdot)-\pi_T\bigr\|_1
 \le 1/1000 ,
\end{equation}
where $\Pi^k(s,\cdot)$ is the law after $k$ steps from $s$ and
$\|\cdot\|_1$ sums absolute entries.

\begin{restatable}[Intersection probability in a well-mixed class]{lemma}{MixedMeeting}
\label{lem:mixed-meeting}
If a class $C$ with $E_C\ne\varnothing$ is well-mixed, then
$p_C\ge 1/(40\ell_{\mathrm{walk}}^2)$.
\end{restatable}

\paragraph{Split by walk scores.}
The \EMPH{walk-score split} operates on a class $C$ with
edges. Choose $k$ uniformly among
the odd integers through $\ell_{\mathrm{walk}}$ and,
independently, $j$ uniformly from $0$ through $2L$.
Given $j$, independently choose for each sink $v$ a score
\EMPH{$\xi_v$} equal to $+2^j$ or $-2^j$ with probability
$2^{-j}/2$ each and to zero otherwise. In each class use
the vector \EMPH{$\xi\coloneqq(\xi_v)_{v\in T_C}$} to
project walk endpoint distributions to scalars. Use the grid spacing
\EMPH{$\eta\coloneqq2^{-\lceil60\log L\rceil}W^{-20}$}.
Initialize the \EMPH{rounded scores} \EMPH{$a_v^{(k)}$} by
setting $a_v^{(0)}\coloneqq \xi_v$ at the sinks. Each step
sets the score of every positive-degree vertex on the
opposite side to the mean of the previous scores of its
neighbors in $E_C$, rounded down to a multiple of $\eta$.
Choose an independent
threshold uniformly among the multiples of $\eta$ in
$[-L^3,L^3)$. For positive-degree vertices, compare
$a_s^{(k)}$ at a source and $a_t^{(k+1)}$ at a sink with
this threshold. Scores at or above the threshold go in the
upper part. Lower scores and vertices with no neighbors
go in the lower part.

\begin{restatable}[A refinement preserves edges and separates sources]{lemma}{ClassRefinement}
\label{lem:class-refinement}
For any class $C$ with $E_C\ne\varnothing$, the walk-score
split places the endpoints of a uniform edge of $E_C$ in
different parts with probability
\[
 O\!\left(\frac{\sqrt{L/\ell_{\mathrm{walk}}}
                  +(\ell_{\mathrm{walk}}+1)\eta}{L^3}\right).
\]
If $C$ fails the mixing condition \eqref{eq:well-mixed},
the split separates two independent sources with law $\pi_S$
with probability $\Omega(L^{-4})$.
\end{restatable}

The partition starts with one class. A refinement applies the
split rule within each current class that has edges. Edges
between classes are ignored by subsequent refinements and
remain in the residual graph.
Use the same choices of $k$, $j$, and threshold for all
classes in that refinement. Each bound in
Lemma~\ref{lem:class-refinement} concerns a single class and
holds with these shared choices.
Subsequent refinements use only edges still inside classes.
Choose the number of refinements uniformly from $0$ through
$K_{\mathrm{split}}-1$, where the limit \EMPH{$K_{\mathrm{split}}$} is
\begin{equation}\label{eq:partition-iterations}
  K_{\mathrm{split}}\coloneqq L^6W^2.
\end{equation}

\begin{proofof}{Lemma~\ref{lem:progress}}
To analyze the stopping rule, use the potential
\EMPH{$\Phi\coloneqq\sum_C |E_C|\log_2 |E_C|$}, with a zero term
for an empty edge set. For a given split of a class $C$,
let $\alpha$ be the fraction of within-class source degree
assigned to its first part. Assigning each edge to its
source's part would decrease $\Phi$ by
\[
  |E_C|\bigl(-\alpha\log_2\alpha
           -(1-\alpha)\log_2(1-\alpha)\bigr)
  \ \ge\ 2|E_C|\alpha(1-\alpha).
\]
Removing the edges that cross the split can only
decrease it further. Conditional on the split,
$2\alpha(1-\alpha)$ is the probability that two independent
sources sampled from $\pi_S$ are separated.
By Lemma~\ref{lem:class-refinement}, the expected potential
drop in a refinement is at least
$\Omega(L^{-4})$ times the number of edges in classes
that fail \eqref{eq:well-mixed}.

Sum these expected drops over the first $K_{\mathrm{split}}$
refinements, starting with potential at most $2L|E|$.
Averaging over the possible stopping times bounds the
expected fraction of edges in classes that fail
\eqref{eq:well-mixed} by $O(L^5/K_{\mathrm{split}})$.
The expected fraction of edges between classes is at most
\[
 O\!\left(
 K_{\mathrm{split}}\,
 \frac{\sqrt{L/\ell_{\mathrm{walk}}}
              +(\ell_{\mathrm{walk}}+1)\eta}{L^3}
 \right)
\]
by summing the first bound of Lemma~\ref{lem:class-refinement}
over refinements. With our parameters both fractions are
$o(1/W)$, so their sum is at most $1/(2W)$ for sufficiently
large $n$. The remaining edges belong to well-mixed classes,
which have the required intersection probability by
Lemma~\ref{lem:mixed-meeting}.
\end{proofof}

\subsection{Transfer the intersection guarantee to uniform edges}

\MixedMeeting*

The proof represents the nine branches of $K_{3,3}$ by
walks in the residual graph. Each step changes sides, so a walk
from a source to a sink takes an odd number of steps. The
algorithm never constructs the nine walks. The parity argument
uses the usual invariance under redrawing a branch, then
relates the crossing counts before and after exchanging sinks.

\begin{restatable}[Intersecting paths]{lemma}{WalkParity}
\label{lem:walk-parity}
In a prepared rectangle, choose three sources $s_i$ and three
sinks $t_j$, allowing repetitions. Suppose $W_{ij}$ is
a residual-graph walk from $s_i$ to $t_j$ for each
$i,j\in\{1,2,3\}$, and all nine walks have the same odd
length. Then for some $i\ne i'$ and $j\ne j'$ there are
steps $(s,t)$ of $W_{ij}$ and $(s',t')$ of $W_{i'j'}$
whose paths $Q_{s,t'}$ and $Q_{s',t}$ intersect in the
common plane drawing.
\end{restatable}

\begin{proofof}{Lemma~\ref{lem:mixed-meeting}}
A walk started at $\pi_S$ alternates between $\pi_S$ and
$\pi_T$. At each step, the probability of choosing a
particular edge is the probability of its starting
vertex, proportional to its degree, times the reciprocal
of that degree. The step is therefore a uniform edge of
the class.

Choose the six branch endpoints independently from their
side distributions. For each branch, sample an
$\ell_{\mathrm{walk}}$-step walk conditional on its prescribed
endpoints. An impossible conditioning is a failure.
By \eqref{eq:well-mixed}, the law of the prescribed pair of
endpoints differs from the endpoint law of an ordinary walk
from $\pi_S$ by at most $1/1000$ in total variation. Maximal
coupling samples these endpoint pairs jointly so that the
probability of disagreement equals their total variation
distance~\cite[Proposition~4.7]{lpw}. When the endpoints
agree, use the same walk sampled conditional on those
endpoints. Thus each branch can be coupled to an ordinary
walk with probability of disagreement at most $1/1000$.
Independent branches have independent prescribed endpoints
and conditional draws, so they can be coupled independently.

The union bound shows that all nine prescribed walks exist
with probability at least $1-9/1000$.
Then Lemma~\ref{lem:walk-parity} gives an intersection for at
least one of the $9\cdot4=36$ ordered pairs of independent branches.
Fix a pair for which that event has probability at least
$(1-9/1000)/36$. Replacing those two walks by
independent ordinary walks costs at most $2/1000$ in
probability, leaving at least $1/40$. A uniform pair of
step positions in the two walks selects such a pair
with probability at least $1/(40\ell_{\mathrm{walk}}^2)$.
At these positions the two edges are independent and
uniform in $E_C$.
\end{proofof}

\WalkParity*

\begin{proof}
Call two branches $W_{ij}$ and $W_{i'j'}$ independent if
$i\ne i'$ and $j\ne j'$. Suppose all pairs of steps on
independent branches give disjoint paths after exchanging sinks.
If independent branches share a vertex, each has a step
incident to it, and exchanging the sinks gives two paths
through that vertex. Thus independent branches share no
vertex, and the six designated endpoints are distinct.

Let \EMPH{$\omega(e,f)$} be the parity of the number of
occurrences of the unordered pair of steps $e,f$ on
independent branches. For any fixed $e$, its weight-one
partners form an even-degree graph. Each occurrence of
$e$ contributes the four walks on branches independent
of its own, which concatenate to a closed walk.

Exchange sinks to define
\[
 \text{\EMPH{$\omega_\times\bigl((s,t'),(s',t)\bigr)$}}
    \coloneqq \omega\bigl((s,t),(s',t')\bigr).
\]
The new partner graphs also have even degrees. For
example, the degree of $s'$ among partners of $(s,t')$
is $\sum_t\omega((s,t),(s',t'))$ modulo two, the old
degree of $s$ among partners of $(s',t')$. Interchanging
the roles of the sides proves the assertion for sinks.
For either weighting, redrawing one arc with endpoints
fixed changes its weighted crossing count by an even
number. Its partner arcs avoid its endpoints. The old and new
arcs together form a closed curve. The even-degree partner arcs
are a sum of closed
curves modulo two, which have even crossing parity with
it.

Use the prescribed paths for the exchanged weighting.
A perturbation puts the arcs in general position while
keeping the disjoint pairs disjoint. The crossing parity
is therefore zero. Move the vertices by a plane
homeomorphism and redraw the arcs as straight chords,
with each side consecutive around a circle. Exactly one
of a disjoint pair of edges and its exchange crosses as
chords. There are $18$ independent pairs of branches,
each contributing the square of the common walk length
in pairs of steps. This total is even, so the original
weighting also has zero crossing parity.

Concatenate the chords on each branch to draw $K_{3,3}$.
Independent branches have no shared bend vertices, so
their crossing parity is precisely that of the original
weighting. The independent-crossing parity of $K_{3,3}$
is odd~\cite{hanani,tutte}. Indeed, each branch has a
four-cycle of independent partners, so the same
redrawing argument preserves parity. A convex drawing
with the two sides consecutive has one crossing for
each choice of two sources and two sinks, hence nine.
This contradicts the supposition.
\end{proof}

\subsection{Find a split that preserves most edges}\label{subsec:sparse-class-refinement}

\ClassRefinement*

\begin{proof}
We need a split that rarely separates neighbors but often
separates two independent sources in a class that fails to mix.
Over the entire walk, averaging can erase at most $\log_2|T_C|$
bits of information about the endpoint. At a random step this
makes the endpoint distributions at the two ends of an edge
close, while the failure to mix keeps the distributions of
independent sources apart. A random projection and a threshold
turn this difference into a split.

\paragraph{Closeness across edges and separation at sources.}
Write \EMPH{$\mu_v^{(k)}\coloneqq\Pi^k(v,\cdot)$} for the law
after $k$ steps from $v$, taking $v$ on the side that makes
the endpoint a sink. The \EMPH{relative entropy} of $\mu$
with respect to $\rho$ is \EMPH{$D_{\mathrm{KL}}(\mu\Vert\rho)$},
given by $\sum_{i:\mu_i>0}\mu_i\log_2(\mu_i/\rho_i)$, with
value $+\infty$ if $\rho_i=0<\mu_i$ for some $i$. Write
\EMPH{$I_k$} for the degree-weighted mean of
$D_{\mathrm{KL}}(\mu_v^{(k)}\Vert\pi_T)$ over the starting side.
Orient a uniform edge from $u$ to $v$ with $u$ on the
starting side for $k$ steps. Conditional on $v$, the
mean of $\mu_u^{(k)}$ is $\mu_v^{(k+1)}$.
The relative-entropy chain rule~\cite[Section~2.5]{ct}
gives
\[
 \mathbb E_{uv}D_{\mathrm{KL}}\bigl(\mu_u^{(k)}\Vert\mu_v^{(k+1)}\bigr)
    =I_k-I_{k+1}.
\]
In fact, splitting the logarithm through
$\mu_v^{(k+1)}$ gives the identity by the conditional
mean relation. This is the side-conditioned version of
the stationary-walk estimate of Benjamini et
al.~\cite[Theorem~8 and Lemma~9]{bdky}.

The drops telescope to at most
$I_0=\sum_{t:\pi_T(t)>0}\pi_T(t)\log_2(1/\pi_T(t))\le\log_2|T_C|\le L$,
since a walk of zero steps ends at its starting sink.
Pinsker's inequality~\cite{pinsker} and Cauchy--Schwarz
give
\begin{equation}\label{eq:entropy}
 \mathbb E_{k,s,t}
 \bigl\|\mu_s^{(k)}-\mu_t^{(k+1)}\bigr\|_1
   =O\!\left(\sqrt{L/\ell_{\mathrm{walk}}}\right)
\end{equation}
for a uniform odd $k\le\ell_{\mathrm{walk}}$ and a uniform
edge $(s,t)$ in $E_C$. For independent sources $s,s'$ of
law $\pi_S$, the average of $\mu_{s'}^{(k)}$ is
$\pi_T$. Convexity therefore gives
\[
 \mathbb E_{s,s'}\|\mu_s^{(k)}-\mu_{s'}^{(k)}\|_1
 \ge \mathbb E_s\|\mu_s^{(k)}-\pi_T\|_1.
\]
Two further steps apply the same stochastic map to both
distributions, so the distance on the right can only decrease.
Thus in a class failing
\eqref{eq:well-mixed} this difference of source vectors
has expected norm greater than $1/1000$ for every such $k$.

\paragraph{Transfer the estimates to the scalar scores.}
The \EMPH{exact score} at step $r$ is the projection
$\operatorname{score}_r(v)\coloneqq\mu_v^{(r)}\cdot\xi$.
It starts at $\xi_v$ and averages the previous scores of the
neighbors at each step. The rounded score $a_v^{(r)}$
differs from it by at most $r\eta$. Each average preserves
the previous error bound and the subsequent rounding adds
less than $\eta$.

For the difference $\Delta$ of two probability
vectors, $\mathbb E|\Delta\cdot\xi|
\le\|\Delta\|_1$ because each coordinate has
expected absolute value one. For a lower bound, let $b_j$
be the number of coordinates of $\Delta$ with
magnitude in $[2^{-j},2^{1-j})$. The probability that
$\xi$ selects at least one of those coordinates is
$\Omega(b_j2^{-j})$, since $b_j2^{-j}\le2$. Condition on
the selected coordinates and on all signs except that of
the first selected coordinate in this bin. At least one
of its two signs gives
$|\Delta\cdot\xi|\ge1$. Averaging over
$j$ yields a probability at least a constant times
$(\|\Delta\|_1-n2^{-2L})/L$ of a score gap
of at least one.

For a uniform edge, the threshold splits its endpoints
with probability at most the difference of their rounded
scores in absolute value divided by $2L^3$. By
\eqref{eq:entropy}, the projection upper bound and the
rounding error give the first claim of the lemma.
For independent sources from a class that fails to mix,
the projection lower bound and source separation give
a score gap of at least one with probability $\Omega(L^{-1})$.
Each exact score has expected absolute value at most one,
so with probability $\Omega(L^{-1})$ both are in
$[-L^3/2,L^3/2]$ and have a gap of at least one. On that
event rounding preserves a gap of at least $1/2$ and
leaves both scores inside the threshold range. A uniform
threshold separates them with probability $\Omega(L^{-3})$.
This proves the
$\Omega(L^{-4})$ source separation bound.
Random projections for $\ell_1$ and walk-based sweep
cuts have precedents in Indyk~\cite{indyk} and Andersen,
Chung, and Lang~\cite{acl}.
\end{proof}

\section{Implement the residual-graph queries}\label{sec:counting}

To prove Lemma~\ref{lem:sums}, at each endpoint we need the
weighted sum over pairs that
survive every coverage test and every set-aside record.
First consider how to process the individual site tests
in a batch.

Fix a \EMPH{group of tests} on one bank of a sliced graph $H$
with a common measured destination $d$ and rounded allowance
$\lambda$. Use one group for direct checks and one for exits
through each hole. A \EMPH{site occurrence} specifies a vertex
and its position on a facial boundary walk, which may visit
the same vertex more than once. Preprocessing fixes the order of these
occurrences on each bank. The records in a group select a
sublist of that order. Records at the same occurrence use
the same position and threshold $d_G(z,d)+\lambda$ in
\eqref{eq:coverage}. A \EMPH{cyclic interval} is a consecutive
run in the circular order of a list, possibly wrapping around
its first position. The empty and full lists are also intervals.

\begin{samepage}
\begin{restatable}[Batched passing intervals]{lemma}{PassingIntervalBatch}
\label{lem:passing-interval-batch}
A sliced graph $H$ with its fixed lists of bank occurrences can be
prepared in expected $\softO(n_H)$ time, where $n_H$ counts
the graph and the occurrence lists. Give the batch $k$ test
records from one group, each with its site position and
threshold, and $m$ candidate vertices of $H$. For each
candidate, the passing records form a cyclic interval in the
group's bank order. The batch returns an empty or full flag
or the first and last passing positions in expected
$\softO(k+m)$ time.
\end{restatable}
\end{samepage}

The next lemma takes all the records for a rectangle and
counts each covered pair once, including pairs that pass
several tests.

\begin{restatable}[Batch of residual neighbor sums]{lemma}{ResidualNeighborBatch}
\label{lem:residual-neighbor-batch}
The input is a prepared rectangle of side size $N$ with its
site tests, hub tests, and set-aside colorings. Suppose it
uses at most \EMPH{$h$} banks and hubs, there are at most
\EMPH{$D$} distinct probe destinations and $D$ tests at any
vertex, and \EMPH{$b$} colorings are stored. Given signed
$O(\log n)$-bit weights on either side and an optional
same-class filter, the batch returns the exact weighted residual
neighbor sum at every vertex of the opposite side in expected time
\[
 N D^{O(h)} 2^{O(b)}(\log n)^{O(h)}.
\]
This bound holds for $h,D\ge 1$ and $h\log(D+L)+b=O(L)$.
\end{restatable}

Each rounded walk average in the partition is a weighted sum
within a class divided by the within-class degree. We still
need to bound the number of batches and ensure the scores fit
in a word.

\begin{restatable}[Implement the partition scores]{lemma}{PartitionScoreImplementation}
\label{lem:partition-score-implementation}
The refinement procedure of Lemma~\ref{lem:progress} can be run
using $O(K_{\mathrm{split}}\ell_{\mathrm{walk}})$ batches of
weighted neighbor sums with $O(\log n)$-bit signed weights and
$O(NK_{\mathrm{split}}\ell_{\mathrm{walk}})$ expected additional
work. Each batch uses the current class coloring.
\end{restatable}

\begin{proofof}{Lemma~\ref{lem:sums}}
Build the structures of Lemma~\ref{lem:passing-interval-batch}
once per sliced graph. Their total expected construction time
is $n^{1+o(1)}$ by Lemma~\ref{lem:local-hierarchy}, and all
batches reuse them.

For one batch, use Lemma~\ref{lem:residual-neighbor-batch}
with $h=(\log L)^{O(1)}$, $\log D=O(L^{3/4})$, and
$b=O(\sqrt L)$. Since $h\log(D+L)+b=o(L)$, the batch cost
is $Nn^{o(1)}$ in expectation, including class-filtered queries.

Lemma~\ref{lem:partition-score-implementation} uses signed
$O(\log n)$-bit weights in $O(K_{\mathrm{split}}\ell_{\mathrm{walk}})$
batches. This is $n^{o(1)}$ batches with $Nn^{o(1)}$ expected
additional work.
\end{proofof}

\subsection{Find the passing intervals}\label{sec:intervals}

\PassingIntervalBatch*

Once we have a passing and a failing site for a candidate,
point distance queries let us find the two ends of its
passing interval by binary search. To find those two sites
in the first place, we merge envelopes that record the
candidate of minimum shifted distance at each site. Where
two envelope pieces overlap, we need the interval on which
one candidate's shifted distance is smaller than the other's.
The following structure supports both queries.

\begin{restatable}[Compare two shifted facial distances]{lemma}{ShiftedFacialComparisons}
\label{lem:shifted-facial-comparisons}
Take a connected undirected plane graph $H$ with positive
integer lengths using $O(\log n)$ bits and site occurrences in
boundary order on one face. With $n_H$ counting the graph and
site list, expected $\softO(n_H)$ preprocessing supports exact
distance queries $d_H(\widehat z,x)$ from a site and queries for
the cyclic interval where
$d_H(\widehat z,x)-d_H(\widehat z,y)\le a$ or
$d_H(\widehat z,x)-d_H(\widehat z,y)<a$.
Here $x,y$ are vertices of $H$ and $a$ is an $O(\log n)$-bit
integer. Each query costs polylogarithmic time.
\end{restatable}

\begin{proofof}{Lemma~\ref{lem:passing-interval-batch}}
The two banks of $H$ share their endpoints, and every
component off the sliced path remains attached to a bank. Fix one group and
work with its distinct occurrences, since repeated records
at an occurrence have identical tests.

\paragraph{Claim (A sink in the exit face).}
If the recorded exits use the same hole, there is a plane
augmentation \EMPH{$H^+$} with a sink \EMPH{$\nu$} such that
$d_{H^+}(\widehat z,\nu)=d_G(z,d)$ at every recorded site.
The augmentation preserves the bank face and distances to
vertices of $H$.

Put $\nu$ in the hole. For each verified exit $pp'$, draw an
arc $p\to\nu$ through its exit corner with length
$w'_{pp'}+d_G(p',d)$ (Figure~\ref{fig:sink}). The arcs can be
drawn without crossings. The site's own exit check
\eqref{eq:witness} gives a route to $\nu$ of length $d_G(z,d)$.
A shorter route could use no long auxiliary edge, and replacing
its last arc by the corresponding exit and global suffix
would give a shorter walk from $z$ to $d$ in $G$. The added
arcs all end at $\nu$, so distances to $H$ are preserved.

\paragraph{Passing sites form an interval.}
Let $(K,y)=(H,d)$ for direct checks and $(K,y)=(H^+,\nu)$
for exits. The test at $\widehat z$ is now
$d_K(\widehat z,b)-d_K(\widehat z,y)\le\lambda$.
Along a shortest path to $b$, the first distance drops
by the length traveled and the second drops by at most
that length. Passing therefore persists. Along a shortest
path to $y$, failure persists by the same argument.
This also works in the directed augmentation since both
paths are directed toward their endpoints. Four alternating
passing and failing sites on one face would force these
passing and failing paths to intersect. Hence the passing
sites form a cyclic interval, including on a recorded
sublist. The same argument works for strict comparisons.

\paragraph{Find the interval endpoints.}
The algorithm uses distance queries in $H$. For an empty
list, return empty intervals. Otherwise, for each candidate $b$,
find sites minimizing and maximizing
\[
 d_H(\widehat z,b)+u(\widehat z),
  \qquad \text{\EMPH{$u(\widehat z)$}}\coloneqq
    -\bigl(\text{recorded threshold at $\widehat z$}\bigr).
\]
If the maximum is nonpositive, all sites pass. If the
minimum is positive, none pass. Otherwise, the two extremal sites
give one passing site and one failing site. Find the single
transition on each connecting arc of the list by binary search,
using the distance queries of Lemma~\ref{lem:shifted-facial-comparisons}.

To batch the extrema, randomly permute the distinct sites and
compute each candidate's score at the first site. Repeatedly
double the processed prefix length, stopping at the end of the list. Freeze each
candidate's previous best score \EMPH{$\beta(b)$} during a doubling.
A new site $\widehat z$ strictly improves the frozen score
exactly when $d_H(\widehat z,b)-\beta(b)<-u(\widehat z)$.
Build a balanced tree on the candidates.
For each node store the lower envelope of
$d_H(\widehat z,b)-\beta(b)$ for its candidates as consecutive runs
of its minimizing candidate in bank order, breaking ties by
a fixed candidate order. The cyclic comparison property gives the
envelope bound, as in the use of facial distance profiles
by Zheng and Prigan~\cite[Section~4]{zp}. Two candidates
cannot alternate four times on the envelope. The order-two
Davenport--Schinzel bound therefore gives at most $2q-1$ runs
for $q$ candidates~\cite{ds}. Merge the two child envelopes by
sweeping their runs in bank order. On an overlap between runs
for $x$ and $y$, use Lemma~\ref{lem:shifted-facial-comparisons}
with shift $\beta(x)-\beta(y)$, using a strict or weak
comparison according to the tie order. Restrict the returned
interval to the recorded sublist by binary search.
At a new site, descend only where a node's minimum improves
the frozen score. Every descended node has a reported
candidate below it, and each reported candidate has
$O(\log(2m))$ ancestors.

Condition on the new prefix as a set. The old prefix is a
uniform subset containing at least half the sites in the new
prefix. At least $j$ reports for a candidate require all its $j$
best sites of the new prefix to lie outside the old one, which
has probability at most $2^{-j}$. The expected number of reports
per candidate is therefore constant per doubling. The envelopes
take $\softO(m)$ time to build per doubling, and a new site or a
report costs polylogarithmic time. Reverse the comparisons and
use upper envelopes for the maxima. Thus the extrema and the
subsequent binary searches cost expected $\softO(k+m)$ time.
\end{proofof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]
  \fill[Blue!7,rounded corners=3pt] (0,0) rectangle (8.2,2.05);
  \fill[white] (6,1.03) ellipse (1.45 and .71);
  \draw[gray] (6,1.03) ellipse (1.45 and .71);
  \draw[very thick,Blue] (.55,.27)--(3.8,.27);
  \node[below] at (2.1,.25) {one bank};
  \draw[Blue,thick,->] (1.25,.27) to[bend left=18] (4.76,1.39);
  \draw[Blue,thick,->] (3.15,.27) to[bend right=13] (5.5,.36);
  \draw[BrickRed,thick,dashed,->] (4.76,1.39)--(6.02,1.03);
  \draw[BrickRed,thick,dashed,->] (5.5,.36)--(6.02,1.03);
  \foreach \x/\y in {1.25/.27,3.15/.27,4.76/1.39,5.5/.36,6.02/1.03}
    \fill (\x,\y) circle (1.5pt);
  \node[above left] at (1.25,.27) {$\widehat z$};
  \node[above left] at (4.76,1.39) {$p$};
  \node[right] at (6.02,1.03) {$\nu$};
  \node[right] at (7.35,.23) {$H$};
\end{tikzpicture}
\caption{The dashed arcs encode distinct continuations to
the same probe destination through the same hole. The route
from $\widehat z$ through its verified exit attains the global
distance to that destination at the conceptual sink.}
\label{fig:sink}
\end{figure}

\subsubsection{The shifted facial comparison structure}

\ShiftedFacialComparisons*

\begin{proof}
A point distance query gives one value. To skip a flat
portion, we test constancy on an entire interval at once.

\paragraph{Claim 1. Recursive contraction.}
Use Klein's multiple-source shortest-path setup~\cite{klein}.
Use the contractions of Das et al.~\cite[Algorithm~1 and Corollary~5.5]{das}.
Make the given face outer and put a new source at the end of
an equal-length spoke at each site occurrence. The new
sources have only outgoing spokes and can be joined in
order by an outer cycle whose edges are forbidden to
shortest paths. Subtract the spoke length when reporting
distances in $H$.

Recursively split the ordered sources into two disjoint
consecutive halves. Omit inactive sources and retain the
boundary order by joining their remaining neighbors on the
outer cycle. For a nonsingleton child, use its two extreme sources in the
parent graph to identify the common shortest-path trees on
the side away from that interval. Their tree edges occur in
every shortest-path tree from a source of the child
interval. Contract each such tree to its root. A surviving
arc enters a root and adds the tail's distance from its own
root to the original arc length. These offsets and the
representative map lift a distance in the child graph to
the distance in the parent graph. At a singleton child, keep
the parent representatives and compute distances with one
shortest-path search, charging its cost to the parent.

The size argument of Das et al.~\cite[Lemma~5.8 and Corollary~5.9]{das}
extends to disjoint halves. Fix an original arc. The sources
whose trees use it form a cyclic interval, so at most two
parents per depth can contain both users and nonusers. A
parent with no users contributes none in its children.
Among nonsingleton children of all-user parents, the arc
is left uncontracted only if its head lies in the region
bounded by the paths from the child's extreme sources to
its tail and the intervening outer boundary arc. These
regions have disjoint interiors. Thus only $O(1)$ graphs
per depth can contain the arc in a shortest-path tree.
Charging each representative to its incoming tree arc,
counting the active sources separately, and suppressing
parallel arcs gives $O(n_H)$ total graph size per depth.
Construction takes $\softO(n_H)$ time per attempt. A query
follows the representative maps and adds offsets through
one branch of the recursion.

To enforce uniqueness, use independent secondary lengths
uniform in $[1,16n_H^4]$ and compare paths lexicographically
by primary and secondary lengths. All leaf-to-vertex paths
are unique with probability at least $1/2$~\cite{mvv}.
When merging parallel arcs, flag a cheapest arc if it ties
with another or was already flagged. An arc is \EMPH{tight}
if the distance to its tail plus its length equals the
distance to its head in the search. Verify that each reachable
nonsource has one tight incoming arc and that it is unflagged.
Tight arcs are acyclic by positivity, so this
certifies uniqueness. Perform contractions and store offsets
with both length components, returning only the primary
component. Restart on failure. The size bound
holds up to any failed search because a consistent refinement
of the original ties agrees with all previously verified
trees. The expected preprocessing time is $\softO(n_H)$.

\paragraph{Claim 2. Constancy can be tested in polylogarithmic time.}
For each interval and each representative, its
\EMPH{normalized distance vector} is the vector of primary
distances from the leaves after subtracting its first entry.
Give this vector an identifier. At a singleton it is zero.
At an internal node, the two child identifiers and
the difference of the two first entries determine the
normalized vector. Sort these triples to assign identifiers.
Contraction offsets add a constant to the whole vector for
a child, so they affect its first distance but not its
identifier. This takes $\softO(n_H)$ total time by Claim~1.

For a query on a range, use the \EMPH{canonical intervals},
the maximal node intervals of the binary tree contained in
the range.
On each interval, compare the normalized vector identifiers
for $x$ and $y$. Equality means the distance difference is
constant there. Use the stored offsets to compare the actual
difference at the first leaf of each interval. The difference
is constant on the whole range exactly when the identifiers
match within every interval and the numeric differences
agree across intervals.

\paragraph{Claim 3. Constancy queries give the threshold interval.}
The strict and weak sublevel sets of the distance difference
are cyclic intervals by facial nonalternation. Find the
longest constant prefix by binary search with Claim~2. If the
whole list is constant, one comparison answers the query.
Otherwise the first change gives adjacent unequal values.
A threshold strictly between them has just one other
transition on the complementary arc. Find it by binary search
with point comparisons. This divides the circle into a low
interval and a high interval.

On the low interval the sequence weakly decreases to its
minimum and then weakly increases, since every lower
sublevel set is an interval. At its midpoint, find the
maximal equal run by constancy queries. If one neighbor of
that run is lower, recurse on that side, which has at most
half the positions. If neither neighbor is lower, the run
attains the minimum. Reverse the comparisons to find the
maximum on the high interval. The resulting monotone
pieces support ordinary binary searches for the strict or
weak threshold, including ties. The total query time is
polylogarithmic.
\end{proof}

\subsection{Evaluate a batch by range sums}

\ResidualNeighborBatch*

\begin{proofof}{Lemma~\ref{lem:residual-neighbor-batch}}
\textbf{Deletion on a bank.}
Lemma~\ref{lem:passing-interval-batch} gives an interval
within one test group. Tests from a fixed probe start on
one bank may belong to several groups, so the passing sites
of a candidate can be separated. Keep the largest threshold
at each site. We delete the sites in an order that lets us
detect when the last passing site is deleted by checking
only its two neighbors in the surviving list.

\noindent\textbf{Claim.}\ \emph{For every nonempty surviving list of sites on a bank, some
site $i$ has the following property for every candidate $x$.
Deleting $i$ loses coverage of $x$ exactly when $x$ passes at
$i$ and fails at its distinct predecessor and successor in the
surviving cyclic order, excluding $i$ itself.}

\emph{Proof of the claim.}
With at most three sites, every other site is a cyclic
neighbor. Otherwise, write \EMPH{$\tau_i$} for the threshold
of the retained test at site $i$. Give each site the addend
$\max_j\tau_j-\tau_i$, taking the maximum over surviving
sites. The test at $i$ passes exactly when the distance
from $i$ plus its addend is at most $\max_j\tau_j$.

Attach a separate leaf at each site by a spoke of common
length greater than the largest addend. Increase the threshold
by the spoke length. Assign each vertex to the leaf of
minimum distance plus addend, breaking ties by a fixed
site order~\cite{cabello,gkm}. Each site owns its leaf, and
each cell is connected because ownership persists along
shortest paths to its leaf. Along a shortest path from any
passing leaf to $x$, every visited vertex's owner also
passes at $x$. Its weighted distance to that vertex is at
most the starting leaf's, so continuing to $x$ preserves
the bound. Each such sequence of cells reaches the owner
of $x$, so the passing cells form a connected subgraph of
the cell-adjacency graph.

Two adjacencies with alternating ends in bank order would
connect alternating boundary leaves by disjoint paths.
Thus the cell-adjacency graph can be drawn by noncrossing
chords. Complete these chords to a polygon triangulation
and take $i$ to be an ear tip, the vertex incident to the two
polygon edges of a leaf triangle in the dual tree~\cite{meisters}.
Only the two cyclic neighbors of $i$ can be adjacent to it.
If $i$ passes and both neighbors fail, connectivity forces
$i$ to be the sole passing site. This proves the claim.

\begin{samepage}
\textbf{Find the deletion order.} With brackets denoting an indicator, put
\[
 \text{\EMPH{$\operatorname{pass}_i(x)$}}\coloneqq
 [x\text{ passes the retained test at }i].
\]
With at least four surviving sites, consider a site $i$
and its current neighbors $j,k$. For each other surviving
site $i'$, count over all endpoints $x$ on the opposite side
of the rectangle, before applying any query's class filter:
\begin{equation}\label{eq:bank-deletion-check}
 \sum_x \operatorname{pass}_i(x)\operatorname{pass}_{i'}(x)
       (1-\operatorname{pass}_j(x))(1-\operatorname{pass}_k(x)).
\end{equation}
\end{samepage}
A positive count exposes a candidate that still passes at
$i'$ although the two-neighbor check reports a loss. The
claim guarantees an $i$ for which every count vanishes.
With at most three sites, choose any site.
The resulting expression for coverage is a sum of terms
with at most three site outcomes.

\paragraph{Evaluate the queries.}
Write \EMPH{$\chi_1,\ldots,\chi_b$} for the stored set-aside
colorings. Let \EMPH{$F_u(v)$} indicate that all tests starting at
$u$ fail for $v$. It is a product of bank failure indicators
and hub failure indicators, using the largest budget at
each hub. The residual-edge indicator is
\[
 [(s,t)\in E] =
 F_s(t)F_t(s)\prod_{j=1}^b\bigl(1-[\chi_j(s)=\chi_j(t)]\bigr).
\]
Expand each bank failure indicator as one minus its sum of
loss terms. Expand the coloring product over subsets
$I\subseteq\{1,\ldots,b\}$, with sign $(-1)^{|I|}$ and one
label equality for each $j\in I$. A current class filter
adds one more equality.

Store a signed copy of an endpoint for each choice of its
bank terms. Attach the coloring sign to the query copy.
Group the records by their test groups and by which site
factors require passage or failure. A
candidate absent from $H$ has an empty passing interval
and a full failing interval. Split a wrapping interval into
two disjoint ordinary intervals. For a sum at $s$, a test
recorded at $s$ asks whether the bounds $[\ell(t),r(t)]$
from the candidate $t$ contain the site position $p(s)$.
This is the pair of inequalities $\ell(t)\le p(s)$ and
$-r(t)\le-p(s)$. A test recorded at $t$ instead supplies
the position $p(t)$ and asks whether
$\ell(s)\le p(t)\le r(s)$, with both bounds supplied by
the query at $s$. In either direction a hub factor is
one comparison of a distance and a budget. Group on the
tuple of required labels to enforce the color equalities.
Within each group, put the signed weights of the opposite
side in an orthogonal range tree and sum the weights
satisfying all the coordinate inequalities~\cite{lueker}.
Summing with the signs of the query copies gives the exact
weighted neighbor sum. The counts in \eqref{eq:bank-deletion-check}
use the same range queries with four site outcomes and unit
weights. They use only individual site intervals, so no deletion
order has to be known to evaluate them.

\paragraph{Charge the site lists and the candidate lists.}
Index the groups of Lemma~\ref{lem:passing-interval-batch}
by $\gamma$. Let $k_\gamma$ be the number of recorded sites
in group $\gamma$ and $m_\gamma$ the number of its candidates.
Each record belongs to one group, so $\sum_\gamma k_\gamma
\le ND$. A group specifies a bank, a measured destination,
an allowance and, for exit records, a hole of the region.
There are at most $h$ banks, $D$ destinations, $O(L)$
allowances and $O(J)$ holes per region. Up to a constant
for the two orientations there are $O(hDL(J+1))$ groups.
Each group gets at most one copy of each candidate endpoint,
so $\sum_\gamma m_\gamma=O(NhDL(J+1))$. The interval
preparation for this batch takes
$\softO(\sum_\gamma(k_\gamma+m_\gamma))$ time.
The deletion procedure uses the same intervals. Deleting a
site only removes it from the list considered by the
deletion test, and its surviving neighbors still use their
indices in the original interval group.

\paragraph{Cost of finding the deletion order.}
In one deletion step, each endpoint supplies at most $hD^2$
queries \eqref{eq:bank-deletion-check}, one for each bank and
proposed pair of a deleted site and a competing site.
Each such query uses four interval groups. For each ordered
tuple of four groups, build a range structure with one
candidate record per eligible vertex. A record reads its
intervals from the lists already prepared. Splitting
wrapping intervals adds only a constant factor per record.
Thus the candidates contribute at most
$N\bigl(O(hDL(J+1))\bigr)^4$ records per deletion step,
up to a constant factor. There are at most $D$ simultaneous
deletion steps, since each active bank loses one site in
each step. With constant-dimensional range sums this cost
is polynomial in $D$ and $\log n$ per endpoint.

\paragraph{Charge the expanded records.}
Each bank contributes at most $D$ loss terms, each with at
most three test factors. Across the banks and hubs of one
endpoint there are $(D+1)^{O(h)}$ choices, including the
constant terms. A group of expanded records fixes the
types of the $O(h)$ tests and their complement choices,
and a subset of the $b$ set-aside colorings. The number
of such groups is at most $D^{O(h)}(\log n)^{O(h)}2^b$:
each test uses one of the interval groups counted above or
a hub, and $h=O(L)$ under the lemma's hypothesis. For each
endpoint and each of its term choices, make a record only
in compatible groups. Bounding the number of compatible
groups by the total number of groups gives, on each side,
at most $N D^{O(h)}(\log n)^{O(h)}2^{O(b)}$ records,
including the ordinary interval copies. Queries and
candidate range-tree records are both included in this
bound. Range sums in $O(h)$ coordinates and matching
color tuples add $(\log n)^{O(h)}2^{O(b)}$ time per record.
Here the log of the number of records is $O(L)$ by the
word-size hypothesis of the lemma. Summing these costs
proves the bound. A signed sum at one vertex includes at
most $N$ neighbors, with each input weight repeated at
most $(D+L)^{O(h)}2^{O(b)}$ times per pair. Its magnitude
therefore uses $O(\log n)$ bits under the stated hypothesis.
\end{proofof}

\subsection{Compute the partition scores from the queries}

\PartitionScoreImplementation*

\begin{proof}
For each refinement of Section~\ref{subsec:sparse-class-refinement},
first query the within-class degrees on both sides with unit
weights. Keep the current class coloring fixed throughout its
walk averages. Let \EMPH{$F_k(v)$} be the rounded score at step $k$
in units of the mesh spacing $\eta$. On the initial sink side
$F_0(v)=\xi_v/\eta$ is an integer. Write $u\sim_C v$ if $u$ and
$v$ are residual neighbors in class $C$, and let $\deg_C(v)$
count those neighbors. For the next step, query with weights
$f(u)=F_k(u)$ on the current side and give each nonisolated
vertex $v$ on the other side the integer
\[
 F_{k+1}(v)\coloneqq
 \left\lfloor\frac{\sum_{u:\,u\sim_C v}F_k(u)}
                   {\deg_C(v)}\right\rfloor.
\]
This is the specified rounding after an average. One batch
does the computation for all current classes, in either
direction.

The initial scores $\xi_v$ have magnitude at most $2^{2L}$. After
$\ell_{\mathrm{walk}}+1$ steps, the absolute integer score
is at most $2^{2L}\eta^{-1}+\ell_{\mathrm{walk}}+1$,
since averaging cannot increase a maximum magnitude and
rounding costs less than one mesh unit per step. This fits
in $O(\log n)$ bits, because $\log(\eta^{-1})=O(\sqrt L+\log L)$
and $\ell_{\mathrm{walk}}=2^{O(\sqrt L)}$. Compare the
scores in mesh units to the sampled threshold. Assign the
next class labels from the old labels and the resulting bits,
compacting labels into a range of size $O(N)$ in linear time.
The degrees, walk scores and threshold tests take
$O(\ell_{\mathrm{walk}})$ batches and
$O(N\ell_{\mathrm{walk}})$ expected other work per refinement.
Equation~\eqref{eq:partition-iterations} bounds their number
by $K_{\mathrm{split}}$, giving the claimed total.
\end{proof}


\begin{thebibliography}{99}
\small\setlength{\itemsep}{2pt}

\bibitem{amw}
A. Abboud, S. Mozes, and O. Weimann.
\href{https://arxiv.org/abs/2305.02946}{What else can Voronoi diagrams do for diameter in planar graphs?}
ESA, 2023.

\bibitem{acl}
R. Andersen, F. Chung, and K. Lang.
\href{https://snap.stanford.edu/class/cs224w-readings/andersen06localgraph.pdf}{Local graph partitioning using PageRank vectors}.
FOCS, 2006.

\bibitem{bdky}
I. Benjamini, H. Duminil-Copin, G. Kozma, and A. Yadin.
\href{https://arxiv.org/html/1111.4853#S2}{Disorder, entropy and harmonic functions}.
\emph{Ann. Probab.}, 2015.

\bibitem{boyer-myrvold}
J. M. Boyer and W. J. Myrvold.
\href{https://doi.org/10.7155/jgaa.00091}{On the cutting edge: Simplified $O(n)$ planarity by edge addition}.
\emph{J. Graph Algorithms Appl.}, 2004.

\bibitem{geomdiam}
K. Bringmann, S. Kisfaludi-Bak, M. K\"unnemann, A. Nusser, and Z. Parsaeian.
\href{https://doi.org/10.4230/LIPIcs.SoCG.2022.21}{Towards sub-quadratic diameter computation in geometric intersection graphs}.
SoCG, 2022.

\bibitem{ovdiam}
K. Bringmann and S. Krinninger.
\href{https://doi.org/10.4230/LIPIcs.DISC.2017.44}{Brief announcement: A note on hardness of diameter approximation}.
DISC, 2017.

\bibitem{cabello}
S. Cabello.
\href{https://arxiv.org/abs/1702.07815}{Subquadratic algorithms for the diameter and the sum of pairwise distances in planar graphs}.
SODA, 2017.

\bibitem{landscape3d}
T. M. Chan, H.-C. Chang, J. Gao, S. Kisfaludi-Bak, H. Le, and D. W. Zheng.
\href{https://doi.org/10.4230/LIPIcs.SoCG.2026.29}{Charting the diameter computation landscape of intersection graphs in 3D and above}.
SoCG, 2026.

\bibitem{landscape2d}
T. M. Chan, H.-C. Chang, J. Gao, S. Kisfaludi-Bak, H. Le, and D. W. Zheng.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2026.54}{Charting the landscape of diameter computation on geometric intersection graphs in the plane}.
ICALP, 2026.

\bibitem{cormode}
G. Cormode and D. Firmani.
\href{https://www.cs.ox.ac.uk/people/graham.cormode/pubs/html/CormodeFirmani13J.html}{A unifying framework for $\ell_0$-sampling algorithms}.
\emph{Distrib. Parallel Databases}, 2014.

\bibitem{ct}
T. M. Cover and J. A. Thomas.
\href{https://onlinelibrary.wiley.com/doi/10.1002/047174882X.ch2}{Elements of Information Theory}.
Second edition, Wiley, 2006.

\bibitem{das}
D. Das, E. Kipouridis, M. Probst Gutenberg, and C. Wulff-Nilsen.
\href{https://arxiv.org/abs/2111.07360}{A simple algorithm for multiple-source shortest paths in planar digraphs}.
SOSA, 2022.

\bibitem{ds}
H. Davenport and A. Schinzel.
\href{https://doi.org/10.2307/2373068}{A combinatorial problem connected with differential equations}.
\emph{Amer. J. Math.}, 1965.

\bibitem{dijkstra}
E. W. Dijkstra.
\href{https://doi.org/10.1007/BF01386390}{A note on two problems in connexion with graphs}.
\emph{Numer. Math.}, 1959.

\bibitem{ddhv}
F. F. Dragan, G. Ducoffe, M. Habib, and L. Viennot.
\href{https://arxiv.org/abs/1803.04660}{Certificates in P and subquadratic-time computation of radius, diameter, and all eccentricities in graphs}.
SODA, 2025.

\bibitem{efl}
J. Erickson, K. Fox, and L. Lkhamsuren.
\href{https://arxiv.org/abs/1804.01045}{Holiest minimum-cost paths and flows in surface graphs}.
STOC, 2018.

\bibitem{erickson-slicing}
J. Erickson.
\href{https://jeffe.web.engr.illinois.edu/teaching/comptop/2023/notes/16-minimum-cut.html}{Minimum cut}.
\emph{Computational Topology}, lecture notes, 2023.

\bibitem{frederickson}
G. N. Frederickson.
\href{https://doi.org/10.1137/0216064}{Fast algorithms for shortest paths in planar graphs, with applications}.
\emph{SIAM J. Comput.}, 1987.

\bibitem{gkm}
P. Gawrychowski, H. Kaplan, S. Mozes, M. Sharir, and O. Weimann.
\href{https://arxiv.org/abs/1704.02793}{Voronoi diagrams on planar graphs, and computing the diameter in deterministic $\softO(n^{5/3})$ time}.
\emph{SIAM J. Comput.}, 2021.

\bibitem{hanani}
H. Hanani (published as Ch. Chojnacki).
\href{https://doi.org/10.4064/fm-23-1-135-142}{\"Uber wesentlich unpl\"attbare Kurven im dreidimensionalen Raume}.
\emph{Fund. Math.}, 1934.

\bibitem{indyk}
P. Indyk.
\href{https://cadmo.ethz.ch/education/lectures/FS18/SDBS/papers/stable.pdf}{Stable distributions, pseudorandom generators, embeddings, and data stream computation}.
\emph{J. ACM}, 2006.

\bibitem{klein}
P. N. Klein.
\href{https://philipnklein.com/publications.html}{Multiple-source shortest paths in planar graphs}.
SODA, 2005.

\bibitem{kms}
P. N. Klein, S. Mozes, and C. Sommer.
\href{https://arxiv.org/abs/1208.2223}{Structured recursive separator decompositions for planar graphs in linear time}.
STOC, 2013.

\bibitem{lpw}
D. A. Levin and Y. Peres, with contributions by E. L. Wilmer.
\href{https://pages.uoregon.edu/dlevin/MARKOV/}{Markov Chains and Mixing Times}.
Second edition, AMS, 2017.

\bibitem{lueker}
G. S. Lueker.
\href{https://escholarship.org/uc/item/9k40c7jc}{A data structure for orthogonal range queries}.
FOCS, 1978.

\bibitem{meisters}
G. H. Meisters.
\href{https://doi.org/10.2307/2319703}{Polygons have ears}.
\emph{Amer. Math. Monthly}, 1975.

\bibitem{miller}
G. L. Miller.
\href{https://www.cs.cmu.edu/~glmiller/Publications/b2hd-millerSimple86.html}{Finding small simple cycle separators for 2-connected planar graphs}.
\emph{J. Comput. Syst. Sci.}, 1986.

\bibitem{mp}
S. Mozes and D. Prigan.
\href{https://arxiv.org/abs/2603.26313}{Distances in planar graphs are almost for free!}
arXiv:2603.26313, 2026.

\bibitem{mvv}
K. Mulmuley, U. V. Vazirani, and V. V. Vazirani.
\href{https://ics.uci.edu/~vazirani/MVV.pdf}{Matching is as easy as matrix inversion}.
STOC, 1987.

\bibitem{pinsker}
M. S. Pinsker.
\href{https://openlibrary.org/books/OL5912677M/Information_and_information_stability_of_random_variables_and_processes}{Information and Information Stability of Random Variables and Processes}.
Holden-Day, 1964.

\bibitem{reif}
J. H. Reif.
\href{https://doi.org/10.1137/0212005}{Minimum $s$-$t$ cut of a planar undirected network in $O(n\log^2 n)$ time}.
\emph{SIAM J. Comput.}, 1983.

\bibitem{tutte}
W. T. Tutte.
\href{https://doi.org/10.1016/S0021-9800(70)80007-2}{Toward a theory of crossing numbers}.
\emph{J. Combin. Theory}, 1970.

\bibitem{zp}
D. W. Zheng and D. Prigan.
\href{https://arxiv.org/abs/2611.05019}{Faster planar diameter using pseudoline envelopes}.
arXiv:2611.05019, 2026.

\bibitem{zwick}
U. Zwick.
\href{https://arxiv.org/abs/cs/0008011}{All pairs shortest paths using bridging sets and rectangular matrix multiplication}.
\emph{J. ACM}, 2002.
\end{thebibliography}
\end{document}